\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype,booktabs,tabularx,enumitem,graphicx,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Sida He},pdftitle={Stability and Convergence of a Regularized Immersed Boundary Method under Dynamic Cartesian Refinement. Part I: Fixed Geometry},pdfsubject={Research manuscript v0.3.3: fixed geometry, prescribed disk rotation, numerical verification and Lean-checked algebra},pdfkeywords={immersed boundary, adaptive mesh refinement, Stokes, convergence, Lean, manufactured solution}}
\usepackage{fancyhdr}
\setlist{nosep,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\newcommand{\curl}{\operatorname{curl}}
\newcommand{\divg}{\operatorname{div}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ip}[2]{\left(#1,#2\right)}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\dual}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\ubar}{\overline u}

\title{Stability and Convergence of a Regularized Immersed Boundary Method\protect\\under Dynamic Cartesian Refinement.\protect\\Part I: Fixed Geometry}
\author{Sida He\\[3pt]
\small Huawei Technologies Co., Ltd.\\
\small\href{mailto:hesida1@huawei.com}{\texttt{hesida1@huawei.com}}\\
\small ORCID: \href{https://orcid.org/0000-0003-0849-6592}{0000-0003-0849-6592}}
\date{27 October 2026\\\small Research preprint, version 0.3.3}
\begin{document}
\maketitle
\noindent{\small\textbf{Disclosure:} Primarily AI-generated text. The author reports no understanding of the proofs; see the disclosure at the end of this manuscript.}\par\medskip
\begin{abstract}
We analyze a conforming variational immersed boundary discretization of the two-dimensional unsteady Stokes equations with a fixed interface. Exactly divergence-free velocities are obtained from Cartesian bicubic Hermite streamfunctions; regularized surface moments impose the boundary condition, and backward Euler time stepping uses constrained orthogonal transfer. Arbitrary local fine-scale enrichments may be added or removed at every step while the complete coarse space is retained. For homogeneous interface data, a common coarse comparison family yields an exact energy identity, a physical no-slip defect of order $\sqrt{\eps}+\sqrt{\ell}$, and velocity convergence without a restriction coupling the time step to the number of mesh changes. We extend this analysis to a disk with prescribed time-dependent angular velocity. A coarse lifting reproduces rigid rotation exactly throughout every regularization support, independently of the refinement pattern and surface partition. Subtracting this lifting reduces the driven problem to the homogeneous constraint spaces with an explicitly controlled forcing perturbation. This gives driven stability, physical slip control, and a quantitative energy error estimate without assuming a uniform multiplier inf--sup condition. The method assumes exact integration and is not a standard staggered-grid AMR scheme. Manufactured unsteady stationary and rotating-disk calculations test the implementation and its quadrature sensitivity. General changes of interface geometry and fluid-driven rigid-body motion remain outside the analysis.
\end{abstract}

\section{Introduction and precise scope}
Regularized immersed boundary (IB) methods transfer information between a background fluid discretization and an independently represented interface. Adaptive mesh refinement introduces a second transfer: the fluid state must be represented in a different discrete space after refinement or coarsening. Stability of either transfer in isolation does not settle the accuracy of their composition. In particular, a small bulk $L^2$ error may remain appreciable after averaging across a thin regularization layer.

The relevant ingredients have substantial prior theory. Peskin's formulation supplies the regularized coupling structure \citep{peskin2002}. Rigorous IB convergence theory includes Mori's velocity estimates for periodic Stokes flow and a small-amplitude dynamic problem \citep{mori2008}, the analysis of discrete-delta properties and local accuracy by Liu and Mori \citep{liumori2012}, and their stationary Stokes velocity and pressure estimates in $L^p$ \citep{liumori2014}. More recently, Li, Pan, and Ruiz-\'{A}lvarez analyzed stationary Stokes discretizations with prescribed outer boundary velocity \citep{lipan2025}. In that setting the singular interface force is given; here the interface reaction is determined through regularized velocity constraints. These works establish essential IB accuracy results, but do not supply the changing-space argument used below.

Prescribed rigid motion in a background-domain multiplier formulation also has a long history \citep{glowinski1997}. Constraint formulations for rigid bodies and their mobility operators were studied by Kallemov et al.\ \citep{kallemov2016}; their reported implementation used uniform grids. Dynamic-mesh Stokes error analysis, including errors introduced by Helmholtz and Stokes projections, predates the present work \citep{brenner2014}. General stable transfer operators for dynamic AMR were analyzed by Lundquist et al.\ \citep{lundquist2021}, and projection jumps also appear in analyses of remeshed moving-domain problems \citep{gawlik2015}. Neither projection contractivity nor the observation that remeshing errors can accumulate is a new claim here.

The neighboring adaptive fictitious-domain literature is equally important. Berrone et al.\ \citep{berrone2019} proved optimal adaptive convergence for an elliptic fictitious-domain formulation with an unknown boundary multiplier. Heltai and Lei developed regularization error estimates \citep{heltai2020} and an adaptive analysis for regularized forcing data \citep{heltai2023}. Their setting emphasizes that the regularization width and the bulk mesh size must be tracked separately. On the algorithmic side, adaptive IB methods go back at least to Roma, Peskin, and Berger \citep{roma1999}. Zeng, Bhalla, and Shen developed a DLM--IB framework on dynamically adaptive collocated grids, including subcycling and non-subcycling time advancement \citep{zeng2022}; IB, multiple resolution levels, and lattice Green functions have also been combined \citep{hou2024}. The present analysis is for a different conforming realization and is not a convergence proof for those implementations. It does not claim that IB with AMR is new.

Computational IB studies also motivate distinguishing boundary enforcement from bulk flow accuracy. He, Yang, Sotiropoulos, and Shen \citep{he2022multiphase} introduced an explicit immersed pressure boundary condition to mitigate spurious penetration through thin flexible structures in two-phase flow. For fixed geometries, Yang et al.\ \citep{yang2021step} coupled large-eddy simulation with IB for a backward-facing step, while Chen et al.\ \citep{chen2025airfoil} used a level-set-based IB method to study airfoil flow transition and vortex evolution. He, Liu, and Shen \citep{he2022canopy} resolved flexible-stem canopy flows with IB, and Zheng et al.\ \citep{zheng2024swimmers} studied a prescribed flapping plate near a free surface using the two-phase IB framework. These studies provide methodological and application context for accurate interface treatment; their turbulent, multiphase, or deforming-body configurations are not covered by the present Stokes analysis. In particular, their computational results are not used as analytical premises for our convergence proof.

Our result concerns a deliberately specified conforming method. The main construction is a family of coarse, divergence-free comparison functions that vanishes on a collar containing every regularization support used during the computation. These functions satisfy all discrete boundary moments exactly, even when the regularization width and surface partition change. Orthogonal transfer preserves their inner products. We use this fact to obtain estimates with no factor counting refinement or coarsening events. The approximation is constructed, rather than postulated through a mesh-uniform constraint inf--sup assumption.

There are three restrictions with practical consequences. First, the Cartesian velocity space is generated by $C^1$ streamfunctions and is not a MAC space. Second, boundary conditions are variational moments with exact integrals, not point-marker equations evaluated by a quadrature rule. Third, the interface geometry is fixed. The stationary-body analysis is extended to prescribed rotation of a circular disk, whose boundary as a geometric set does not move. The common collar construction does not provide the corresponding argument for translation or rotation of a noncircular body. These restrictions make it possible to separate a complete theorem from implementation-specific questions that remain open.

The prescribed-rotation extension is a fixed-geometry result, not a general moving-body theorem. We construct a common discrete lifting from a cutoff quadratic streamfunction, so that the nonzero regularized moments are feasible for every admissible mesh configuration. The transformed forcing retains both the angular-acceleration term and the endpoint viscous lifting term. The resulting convergence proof uses the homogeneous theory with a vanishing forcing perturbation. The background-domain extension includes prescribed interior forcing to represent rigid rotation; no conclusion about a physical torque is inferred from an uncorrected interface multiplier.

The analysis does not prescribe an error-based marking rule. It permits arbitrary choices of the admissible local enrichments, and therefore concerns stability and convergence under dynamic adaptation, not adaptive optimality. The spatial rate is expressed in the size of the retained coarse grid. Refining a small patch while holding the coarse grid fixed is not a convergence sequence covered by our limit theorem.

\section{Continuous problem and regularized constraints}\label{sec:setting}
Let $\Omega=(0,1)^2$. Let $B\Subset\Omega$ be a simply connected body with a connected $C^5$ boundary $\Gamma$, and put $F=\Omega\setminus\overline B$. The smoothness assumption is convenient for the quantitative collar construction; weaker assumptions suffice for several intermediate results. Define
\begin{align}
 U&=\{v\in H^1_0(\Omega)^2:\divg v=0\}, &\norm v_U&=\norm{\nabla v}_{L^2(\Omega)},\label{eq:U}\\
 V&=\{v\in U:\gamma_\Gamma v=0\}, &H&=\overline V^{\,L^2(\Omega)^2},\label{eq:V}\\
 a(v,w)&=\nu\ip{\nabla v}{\nabla w}_{L^2(\Omega)},&&\nu>0.\label{eq:a}
\end{align}
We write $\norm\cdot_0$ for the bulk $L^2$ norm. By Poincare's inequality, $\norm\cdot_U$ is equivalent to the $H^1$ norm on $U$.

Given $u_0\in H$ and $f\in L^2(0,T;U')$, the target problem is
\begin{equation}\label{eq:weak}
 u\in L^2(0,T;V)\cap C([0,T];H),\qquad
 \dual{\partial_t u}{v}+a(u,v)=\dual f v\quad(v\in V),\qquad u(0)=u_0.
\end{equation}
The derivative belongs to $L^2(0,T;V')$. Applying the coercive evolution-form theorem of J.-L.\ Lions to $V\subset H\subset V'$ gives a unique solution; see \citet[Theorem 10.9]{brezis2011}. The Hilbert-triple chain rule for variational evolution equations \citep[Chapter 3]{lionsmagenes1972} then gives the energy identity
\begin{equation}\label{eq:continuous-energy}
 \tfrac12\norm{u(t)}_0^2+\int_0^t a(u,u)\,ds
 =\tfrac12\norm{u_0}_0^2+\int_0^t\dual f u\,ds.
\end{equation}
This is a background-domain description. To represent a rigid solid rather than a second interior fluid, take $u_0=0$ in $B$ and require $f$ to vanish on tests supported in $B$. The interior subproblem then has zero data and its solution is zero. In particular, a bulk force supported in $F$, extended by zero into $B$, has the required property. The pressure is eliminated by testing in $U$; the theory below does not establish a pressure estimate.

Fix a nonnegative, even $\rho\in C_c^\infty(\R^2)$ with $\int\rho=1$ and support in the unit ball. Set $\rho_\eps(x)=\eps^{-2}\rho(x/\eps)$. If $Ev$ is the zero extension of $v\in H^1_0(\Omega)^2$, define
\begin{equation}\label{eq:J}
 J_\eps v=\gamma_\Gamma(\rho_\eps*Ev),\qquad
 b_\eps(v,\mu)=\int_\Gamma \mu\cdot J_\eps v\,ds.
\end{equation}
The force operator is the adjoint of this variational interpolation, retaining the power-compatible coupling of the IB formulation \citep{peskin2002}. Kernel moment conditions and their consequences for discrete IB accuracy are studied in \citet{liumori2012}; our operator is instead an exact continuum convolution. No sampling or quadrature operator is included in \eqref{eq:J}.

Let $\mathcal P$ partition $\Gamma$ into arclength panels, and let $\ell$ be the largest panel length. Let $\Lambda_\mathcal P$ be the space of vector-valued panelwise constants and $\Pi_\mathcal P$ the $L^2(\Gamma)^2$ orthogonal projector onto it. The constraint is
\begin{equation}\label{eq:moments}
 b_\eps(v_h,\mu)=0\quad\hbox{for all }\mu\in\Lambda_\mathcal P,
 \qquad\hbox{equivalently }\Pi_\mathcal P J_\eps v_h=0.
\end{equation}
The surface panels need not coincide with bulk cell intersections. Throughout a run the widths $\eps$, the panels, and the local refinement patches may change. Their maximal widths over that run will be denoted by $\bar\eps$ and $\bar\ell$.

\section{A physical interface-defect estimate}\label{sec:trace}
\begin{lemma}[Uniform regularized trace and moment defect]\label{lem:trace}
For sufficiently small $\eps>0$ and $v\in U$,
\begin{align}
 \norm{J_\eps v}_{H^{1/2}(\Gamma)}&\le C\norm v_U,\label{eq:uniformtrace}\\
 \norm{\gamma_\Gamma v-J_\eps v}_{L^2(\Gamma)}&\le C\sqrt\eps\,\norm v_U.\label{eq:tracediff}
\end{align}
If \eqref{eq:moments} holds, then
\begin{equation}\label{eq:slip}
 \norm{\gamma_\Gamma v}_{L^2(\Gamma)}
 \le C(\sqrt\eps+\sqrt\ell)\norm v_U.
\end{equation}
The constants depend on the fixed geometry and kernel, not on the bulk mesh, panel positions, or the number of panels.
\end{lemma}
\begin{proof}
Zero extension is bounded from $H^1_0(\Omega)$ into $H^1(\R^2)$ \citep[Theorems 3.18--3.19]{ern2021}. Young's convolution inequality, also used in \citet[Lemma 3]{heltai2020}, gives uniform $H^1$ boundedness of convolution. The trace theorem \citep[Theorem 3.10(iii)]{ern2021}, applied on a fixed neighborhood of $\Gamma$, proves \eqref{eq:uniformtrace}. For $w=Ev-\rho_\eps*Ev$, the first-order mollification bound \citep[Lemma 4, equation (8), with $s=1$]{heltai2020} and convolution boundedness give
\[
 \norm w_{L^2(\R^2)}\le C\eps\norm v_U,
 \qquad \norm w_{H^1(\R^2)}\le C\norm v_U.
\]
The multiplicative trace inequality yields the following bound on a fixed neighborhood of $\Gamma$. One obtains this version by transferring the face inequality of \citet[Lemma 12.15]{ern2021}, with $p=2$, through fixed smooth charts and a finite partition of unity; chart derivatives are absorbed into the $H^1$ norm:
\[
 \norm{\gamma_\Gamma w}_{L^2(\Gamma)}^2
 \le C\norm w_{L^2(\R^2)}\norm w_{H^1(\R^2)}
 \le C\eps\norm v_U^2.
\]
This proves \eqref{eq:tracediff}.

The panel estimate is the fractional Poincare inequality \citep[Lemma 3.26]{ern2021}. For completeness, its direct proof here is short: on an arclength interval $I$ of length $\ell_I$, the panel average $z_I$ satisfies
\[
 \int_I|z-z_I|^2\,ds
 =\frac1{2\ell_I}\int_I\!\int_I|z(s)-z(t)|^2\,ds\,dt
 \le\frac{\ell_I}{2}\int_I\!\int_I
 \frac{|z(s)-z(t)|^2}{|s-t|^2}\,ds\,dt.
\]
Summing over panels, with the equivalent arclength definition of the surface fractional norm, proves
\[
 \norm{(I-\Pi_\mathcal P)z}_{L^2(\Gamma)}
 \le C\sqrt\ell\,\norm z_{H^{1/2}(\Gamma)}.
\]
Under \eqref{eq:moments}, $J_\eps v=(I-\Pi_\mathcal P)J_\eps v$. Combine this observation with \eqref{eq:uniformtrace}, \eqref{eq:tracediff}, and the triangle inequality.
\end{proof}

Estimate \eqref{eq:slip} concerns the physical trace of the reconstructed conforming velocity, not a discrete residual that vanishes by definition. No multiplier inf--sup estimate is used. The estimate is useful in a time-integrated norm: viscous dissipation bounds $\int\norm{u_h}_U^2$, but does not by itself bound the gradient at each isolated remeshing instant.

The distinction between a satisfied discrete boundary equation and physical impermeability is also relevant to the spurious-penetration issue addressed computationally by \citet{he2022multiphase}. Their remedy acts through an immersed pressure boundary condition in a two-phase finite-difference solver. Here \eqref{eq:slip} controls the full velocity trace by regularized moments and viscous energy; it is a different mechanism and does not analyze that pressure-boundary algorithm.

\section{Cartesian spaces and a common constrained approximation family}
\label{sec:spaces}

\subsection{A concrete two-level conforming construction}
Let $h=1/M$, where $M$ is a positive integer, and let $\mathcal T_h$ be
the uniform partition of $\Omega$ into squares of side $h$. On a rectangle,
write $\mathbb Q_3$ for polynomials of degree at most three in each variable.
Let $S_h\subset H^2_0(\Omega)$ be the clamped Cartesian bicubic Hermite
space. Its local degrees of freedom at each vertex are the value,
the two first derivatives, and the mixed derivative $\partial_{xy}$.
Matching these degrees of freedom gives a globally $C^1$ function. The
boundary degrees of freedom are set to zero, so that both the function
and its normal derivative vanish on $\partial\Omega$. This is the
standard Cartesian Bogner--Fox--Schmit construction; see, for example,
\citet{bfs2020} for its tensor-product description and interpolation
estimates.

For a coarse cell $K\in\mathcal T_h$, divide $K$ into four squares of side
$h/2$. Define $B_h(K)$ to consist of the $C^1$ piecewise bicubics on this
subdivision whose value and gradient vanish on $\partial K$. Extending
such a function by zero gives an element of $H^2_0(\Omega)$. Equivalently,
all Hermite degrees of freedom at the eight boundary vertices are zero
and the four degrees of freedom at the center vertex are free. Hence
$\dim B_h(K)=4$. For any set $\mathcal A\subset\mathcal T_h$, put
\begin{equation}\label{eq:cartesian-spaces}
 S_{h,\mathcal A}=S_h+\sum_{K\in\mathcal A}B_h(K),\qquad
 X_{h,\mathcal A}=\curl S_{h,\mathcal A},\qquad
 \curl\psi=(\partial_y\psi,-\partial_x\psi).
\end{equation}
Every $X_{h,\mathcal A}$ is a finite-dimensional subspace of $U$.
Incompressibility holds exactly, since $\divg\curl\psi=0$ in
distributions for $\psi\in H^2$. The zero boundary gradient of the
streamfunction gives the outer homogeneous velocity condition.

This construction retains the full coarse space and adds local fine-grid
degrees of freedom. All the spaces are contained in the uniform $h/2$
master space, but only cells in $\mathcal A$ carry the additional center
degrees of freedom. Adding or deleting an arbitrary cell from
$\mathcal A$ is a genuine local refinement or coarsening of this
specified conforming space. The zero value and gradient of each local
enrichment on the coarse-cell boundary prevent a conformity defect at
a coarse--fine interface. We do not identify this space with the full
space of every possible hanging-node implementation.

For a regularization width $\eps$ and a panel space $\Lambda_\mathcal P$,
define
\begin{equation}\label{eq:spatial-Z}
 Z_{h,\mathcal A,\eps,\mathcal P}
 =\{v_h\in X_{h,\mathcal A}:b_\eps(v_h,\mu)=0
       \text{ for every }\mu\in\Lambda_\mathcal P\}.
\end{equation}
These are exact surface-moment constraints. Linear independence of their
rows is neither assumed nor needed for the velocity approximation
arguments below.

\subsection{A family present in every configuration}
Let $\bar\eps$ be an upper bound for every regularization width in one
run. Define the union of coarse cells
\begin{equation}\label{eq:collar-cells}
 \begin{aligned}
 D_{h,\bar\eps}
 &=\bigcup\{K\in\mathcal T_h:
       K\cap\{x:\dist(x,\Gamma)\le\bar\eps\}\ne\varnothing\},\\
 K_{h,\bar\eps}
 &=\{v_h\in\curl S_h:v_h=0\text{ on }D_{h,\bar\eps}\}.
 \end{aligned}
\end{equation}
The equalities defining $K_{h,\bar\eps}$ are polynomial identities on
specified coarse cells, and therefore define a finite-dimensional
linear space. They impose zero \emph{velocity}; they do not impose zero
streamfunction on the immersed collar. The latter would unnecessarily
exclude circulation modes.

If $0<\eps\le\bar\eps$, every kernel support centered on $\Gamma$ lies
inside $D_{h,\bar\eps}$. Thus
\begin{equation}\label{eq:common-inclusion}
 K_{h,\bar\eps}\subset V,
 \qquad
 K_{h,\bar\eps}\subset
 Z_{h,\mathcal A,\eps,\mathcal P}
 \quad\text{for every }\mathcal A,\mathcal P,
 \quad 0<\eps\le\bar\eps.
\end{equation}
In particular, an orthogonal transfer onto any of these constraint
spaces fixes every element of $K_{h,\bar\eps}$. The next result shows
that this common family is large enough to approximate the physical
solution space.

\begin{lemma}[Common recovery family]\label{lem:recovery}
Let $h_m\to0$ and $\bar\eps_m\to0$. For each $w\in V$ there exist
$w_m\in K_{h_m,\bar\eps_m}$ such that
\begin{equation}\label{eq:recovery}
 \norm{w_m-w}_U\longrightarrow0.
\end{equation}
The sequence $w_m$ is independent of the refinement sets, the panel
partitions, and the individual regularization widths used during run
$m$, provided those widths do not exceed $\bar\eps_m$. No relation
between $h_m$ and $\bar\eps_m$ is required.
\end{lemma}
\begin{proof}
The restrictions of $w$ to $B$ and $F$ belong to the zero-trace
solenoidal $H^1$ spaces on these domains. The standard solenoidal density
theorem on bounded Lipschitz domains, applied separately in the two
domains, gives smooth divergence-free fields compactly supported in
$B$ and $F$ that converge to these restrictions in $H^1$; see
\citet[Section III.4]{galdi2011}. Their zero extensions and sums form
a sequence $w^{(j)}\in C_c^\infty(\Omega)^2$ converging to $w$ in $U$.
For each $j$, $w^{(j)}$ vanishes on a neighborhood of $\Gamma$ and is
globally divergence free. This domainwise construction is valid in the
multiply connected exterior region; it does not assert that the
streamfunction has the same constant on its different boundary
components.

For a fixed such field $w^{(j)}$, define explicitly
\[
 \psi^{(j)}(x,y)=\int_0^y w^{(j)}_1(x,s)\,ds.
\]
Since $\divg w^{(j)}=0$ and $w^{(j)}_2(x,0)=0$, one has
$\partial_y\psi^{(j)}=w^{(j)}_1$ and
$\partial_x\psi^{(j)}=-w^{(j)}_2$. The zero outer velocity implies
$\psi^{(j)}=0$ and $\nabla\psi^{(j)}=0$ on the outer square. On the
connected collar of $\Gamma$, $\psi^{(j)}$ is a constant, which need
not be zero. Thus $\psi^{(j)}$ is a smooth clamped streamfunction.

Let $I_h\psi^{(j)}\in S_h$ be its bicubic Hermite interpolant.
The Cartesian Hermite interpolation estimate, for example
\citet[equation (52), with $m=2$]{bfs2020}, gives
\begin{equation}\label{eq:BFS-interpolation}
 \norm{I_h\psi^{(j)}-\psi^{(j)}}_{H^2(\Omega)}
 \le C h^2\norm{\psi^{(j)}}_{H^4(\Omega)}.
\end{equation}
If $w^{(j)}$ vanishes whenever $\dist(x,\Gamma)<r_j$, and
$\bar\eps_m+\sqrt2h_m<r_j$, every coarse cell in
$D_{h_m,\bar\eps_m}$ lies in this constant-streamfunction collar.
Hermite interpolation reproduces the constant exactly on such a cell.
Consequently,
$\curl I_{h_m}\psi^{(j)}\in K_{h_m,\bar\eps_m}$ for all sufficiently
large $m$, and it converges to $w^{(j)}$ in $U$.

Choose $j=j(m)$ tending to infinity sufficiently slowly that both this
collar inclusion and the interpolation convergence hold, while
$\norm{w^{(j(m))}-w}_U\to0$. The triangle inequality proves
\eqref{eq:recovery}.
\end{proof}

The collar is used to construct comparison functions. The actual
discrete solution is constrained only by \eqref{eq:spatial-Z}; it is
not required to vanish on $D_{h,\bar\eps}$.

\subsection{A quantitative collar construction}
For a velocity $w$ that is smooth separately in the body and the fluid,
write
\[
 \mathcal M(w)=\norm w_{W^{3,\infty}(B)}
             +\norm w_{W^{3,\infty}(F)}.
\]
All restrictions and traces in the next lemma are understood in the
Sobolev sense. A globally $H^1$ velocity with a jump in its first
derivatives across $\Gamma$ is allowed.

\begin{lemma}[Quantitative common approximation]\label{lem:collar}
There are constants $c_0,C>0$, depending only on the fixed geometry,
such that the following holds. If $h+\bar\eps<c_0$, there is a linear
operator $Q_{h,\bar\eps}$ from
$V\cap[W^{3,\infty}(B)^2\times W^{3,\infty}(F)^2]$
into $K_{h,\bar\eps}$ satisfying
\begin{equation}\label{eq:collar-rate}
 \norm{Q_{h,\bar\eps}w-w}_{H^1(\Omega)}
 \le C\sqrt{h+\bar\eps}\,\mathcal M(w).
\end{equation}
For fixed $h,\bar\eps$, this operator commutes with the weak time
derivative whenever $w$ belongs to the Bochner $H^1$ space in the
stated piecewise regularity class, with
$w(t),\partial_t w(t)\in V$ almost everywhere. Hence the same estimate
applies almost everywhere to the time derivative of the approximation
error, with $\mathcal M(\partial_t w)$ on the right.
\end{lemma}
\begin{proof}
The signed-distance tubular coordinates used below are standard for a smooth
fixed interface; see also the geometric setup in \citet{bfs2020}.
The flattening and width-dependent estimates are derived here.
As in the preceding proof, set
$\psi(x,y)=\int_0^y w_1(x,s)\,ds$. Then
$\curl\psi=w$, $\psi\in H^2_0(\Omega)$, and $\psi$ is separately
$W^{4,\infty}$ on $B$ and $F$. Its piecewise $W^{4,\infty}$ norm is
bounded by $C\mathcal M(w)$. Since $\nabla\psi=0$ on the connected
interface, $\psi|_\Gamma=c$ for one scalar $c$. Taylor's formula along
the interface normals gives, on either side and in a fixed tubular
neighborhood,
\begin{equation}\label{eq:quadratic-vanishing}
 |\psi-c|\le C d^2\mathcal M(w),\qquad
 |\nabla\psi|\le C|d|\mathcal M(w),
\end{equation}
where $d$ is the signed distance to $\Gamma$.

Choose a fixed smooth cutoff $\chi$ with $\chi(s)=1$ for $|s|\le1$
and $\chi(s)=0$ for $|s|\ge2$. Put
\begin{equation}\label{eq:delta-choice}
 \delta=4(\bar\eps+\sqrt2h),\qquad
 \psi_\delta=\psi-\chi(d/\delta)(\psi-c)
\end{equation}
inside the tubular neighborhood, and set $\psi_\delta=\psi$ elsewhere.
Choose $c_0$ sufficiently small that the $2\delta$ collar is contained
in that neighborhood and disjoint from $\partial\Omega$. This preserves
the clamped outer condition. The modified streamfunction equals $c$
on $|d|\le\delta$, and thus removes the original interface derivative
jumps completely: $\psi_\delta\in H^4(\Omega)\cap H^2_0(\Omega)$.

The difference $\psi_\delta-\psi$ is supported in a set of area
$O(\delta)$. By \eqref{eq:quadratic-vanishing}, the zeroth, first, and
second derivatives of this difference are bounded pointwise by
$C\delta^2\mathcal M(w)$, $C\delta\mathcal M(w)$, and
$C\mathcal M(w)$, respectively. Consequently,
\begin{equation}\label{eq:flatten-H2}
 \norm{\psi_\delta-\psi}_{H^2(\Omega)}
 \le C\sqrt\delta\,\mathcal M(w).
\end{equation}
On the transition region $\delta<|d|<2\delta$, the fourth derivatives
of the cutoff product are bounded by
$C\delta^{-2}\mathcal M(w)$. Indeed, the terms with four and three
cutoff derivatives are multiplied by $\psi-c=O(\delta^2)$ and
$\nabla\psi=O(\delta)$, respectively; the terms with two cutoff
derivatives multiply bounded second derivatives of $\psi$. The
remaining terms are no larger for sufficiently small $\delta$.
Derivatives of the signed-distance function are bounded on the fixed
tubular neighborhood. Since this transition region also has area
$O(\delta)$, we obtain
\begin{equation}\label{eq:flatten-H4}
 \norm{\psi_\delta}_{H^4(\Omega)}
 \le C(1+\delta^{-3/2})\mathcal M(w).
\end{equation}

Define $Q_{h,\bar\eps}w=\curl I_h\psi_\delta$. A coarse cell meeting
the $\bar\eps$ collar is contained in the collar of width
$\bar\eps+\sqrt2h<\delta$, where $\psi_\delta=c$. Exact constant
reproduction therefore proves $Q_{h,\bar\eps}w\in K_{h,\bar\eps}$.
Combining \eqref{eq:BFS-interpolation}, \eqref{eq:flatten-H2}, and
\eqref{eq:flatten-H4} gives
\[
 \norm{Q_{h,\bar\eps}w-w}_{H^1(\Omega)}
 \le C\bigl(\sqrt\delta+h^2(1+\delta^{-3/2})\bigr)\mathcal M(w).
\]
Because $\delta\ge4\sqrt2h$ and
$\delta\le C(h+\bar\eps)$, this is \eqref{eq:collar-rate}.

Finally, the construction $w\mapsto\psi$, extraction of its constant
trace $c$, multiplication by the fixed cutoff, and Hermite
interpolation are all linear. For fixed $h,\bar\eps$, the resulting
operator is bounded from the stated piecewise regularity class,
equipped with the norm $\mathcal M$, into $H^1(\Omega)^2$; this follows
also from \eqref{eq:collar-rate} and the continuous inclusion of that
class in $H^1(\Omega)^2$. The geometry, $\delta$, and the coarse grid
are fixed throughout the run. A bounded linear map commutes with
Bochner weak differentiation, which proves the last assertion.
\end{proof}

The error in \eqref{eq:collar-rate} is expressed in the retained coarse
mesh size. It proves a robust approximation property, rather than
optimality of an adaptive marking strategy. It remains valid when the
regularization support intersects coarse--fine boundaries because the
comparison function is already zero on the entire support. No
uniform estimate for the boundary multiplier is inferred from this
construction.

\section{Time stepping and exact energy balance}\label{sec:energy}
Choose a time partition $0=t_0<\cdots<t_N=T$, with $\tau_n=t_n-t_{n-1}$. At time level $n$, choose any admissible set of refined coarse cells $\mathcal A^n$, any $\eps_n>0$, and any surface panel partition $\mathcal P^n$. Let
\begin{equation}\label{eq:Z}
 Z^n=\{v_h\in X_{h,\mathcal A^n}:\Pi_{\mathcal P^n}J_{\eps_n}v_h=0\},
 \qquad P^n:L^2(\Omega)^2\longrightarrow Z^n
\end{equation}
be the exact bulk $L^2$ orthogonal projector. All spaces use the same physical integrals and the same bilinear form $a$; in particular the mass inner product is not changed by mass lumping.

Set $u^0=P^0u_0$ and $f^n=\tau_n^{-1}\int_{t_{n-1}}^{t_n}f(t)\,dt$. The scheme is
\begin{equation}\label{eq:scheme}
 u^n\in Z^n,\qquad
 \ip{(u^n-P^nu^{n-1})/\tau_n}{v_h}+a(u^n,v_h)=\dual{f^n}{v_h}
 \quad(v_h\in Z^n).
\end{equation}
All bulk inner products without subscripts are in $L^2(\Omega)^2$. Backward Euler with projection of the old velocity onto the new space is an established dynamic-mesh Stokes construction; compare \citet[Algorithm 2.2]{brenner2014}. Here the projector also enforces the regularized interface moments. Because the mass form plus $\tau_na$ is positive definite on $Z^n$, this problem has a unique velocity, whether or not the surface constraints are linearly independent.

Equivalently, one may solve on $X_{h,\mathcal A^n}$ with a multiplier in $\Lambda_{\mathcal P^n}$. In finite dimensions, the residual functional of the constrained minimizer vanishes on the kernel of the constraint map and therefore belongs to the range of its transpose. A multiplier exists, although it may not be unique. This observation is not a claim of uniform conditioning or convergence of that multiplier.

Testing by the current velocity and using dual coupling to cancel constraint terms are established energy arguments; see, for example, \citet[Proposition 3]{boffi2015} in a distributed-multiplier elastic FSI setting. We use the same elementary energy principle, not their elastic-body theorem. The identity below additionally keeps the loss from transfer between our changing constraint spaces; its contractive-transfer mechanism is consistent with \citet[Section 2]{lundquist2021}.

\begin{proposition}[Energy identity]\label{prop:energy}
For every step of \eqref{eq:scheme},
\begin{equation}\label{eq:energy}
 \norm{u^n}_0^2-\norm{u^{n-1}}_0^2
 +\norm{u^n-u^{n-1}}_0^2+2\tau_na(u^n,u^n)
 =2\tau_n\dual{f^n}{u^n}.
\end{equation}
Moreover,
\begin{equation}\label{eq:lossdecomposition}
 \norm{u^n-u^{n-1}}_0^2
 =\norm{u^n-P^nu^{n-1}}_0^2
  +\norm{(I-P^n)u^{n-1}}_0^2.
\end{equation}
Consequently,
\begin{equation}\label{eq:energybound}
 \max_{0\le n\le N}\norm{u^n}_0^2
 +\sum_{n=1}^N\tau_n\norm{u^n}_U^2
 +\sum_{n=1}^N\norm{u^n-u^{n-1}}_0^2
 \le C_\nu\left(\norm{u_0}_0^2+\norm f_{L^2(0,T;U')}^2\right).
\end{equation}
\end{proposition}
\begin{proof}
Orthogonality gives $\ip{P^nu^{n-1}}{u^n}=\ip{u^{n-1}}{u^n}$. Test \eqref{eq:scheme} with $u^n$ and apply
\[
 2\ip{x-y}{x}=\norm x_0^2-\norm y_0^2+\norm{x-y}_0^2.
\]
This is \eqref{eq:energy}. The two terms $u^n-P^nu^{n-1}\in Z^n$ and $P^nu^{n-1}-u^{n-1}\perp Z^n$ are orthogonal, proving \eqref{eq:lossdecomposition}. Sum \eqref{eq:energy}, use Young's inequality on the right-hand side, and use Jensen's inequality for the time averages of $f$.
\end{proof}

\begin{corollary}[Time-integrated physical no-slip defect]\label{cor:slip}
Let $U_h(t)=u^n$ on $(t_{n-1},t_n]$. Then
\begin{equation}\label{eq:integratedslip}
 \norm{\gamma_\Gamma U_h}_{L^2(0,T;L^2(\Gamma))}
 \le C_{\nu,\Gamma,\rho}(\sqrt{\bar\eps}+\sqrt{\bar\ell})
 \left(\norm{u_0}_0+\norm f_{L^2(0,T;U')}\right).
\end{equation}
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:trace} on each time interval and then \eqref{eq:energybound}.
\end{proof}

\begin{lemma}[The common comparison cancels transfer]\label{lem:cancel}
If $w_h\in Z^n$ for every $n$, then
\begin{equation}\label{eq:cancel}
 \ip{P^nu^{n-1}}{w_h}=\ip{u^{n-1}}{w_h},\qquad
 \ip{u^n-u^{n-1}}{w_h}
 =\tau_n\{\dual{f^n}{w_h}-a(u^n,w_h)\}.
\end{equation}
If $z_h(t)$ takes values in a fixed subspace of every $Z^n$, then also $P^nz_h(t)=z_h(t)$ at all times. Thus no jump of the comparison function is introduced at a mesh change.
\end{lemma}
\begin{proof}
Both statements follow directly from the defining orthogonality of $P^n$. The collar construction in Section~\ref{sec:spaces} supplies the comparison functions required by this lemma.
\end{proof}

\section{Convergence with arbitrarily frequent mesh changes}\label{sec:convergence}
We index complete computations by $m$. The coarse mesh size is $h_m$;
the time partition, the selected refined cells, the regularization widths,
and the surface partitions may all depend on $m$. Write
\[
 \bar\eps_m=\max_{0\le n\le N_m}\eps_m^n,\qquad
 \bar\ell_m=\max_{0\le n\le N_m}\ell_m^n,\qquad
 \tau_{\max,m}=\max_{1\le n\le N_m}\tau_m^n.
\]
The maxima include the choices used to define the initial projector.
Let $U_m(t)=u_m^n$ on $(t_{n-1},t_n]$ and $U_m(0)=u_m^0$.
The following theorem is qualitative; it requires no regularity of an
interface multiplier.

\begin{theorem}[Strong velocity convergence]\label{thm:convergence}
Let $u_0\in H$ and $f\in L^2(0,T;U')$. Suppose
\begin{equation}\label{eq:parameters-to-zero}
 h_m+\bar\eps_m+\bar\ell_m+\tau_{\max,m}\longrightarrow0.
\end{equation}
At every time level choose any admissible refinement patch and impose
the exact moment constraints in \eqref{eq:Z}. Let $u_m^0=P_m^0u_0$ and
let $u_m^n$ solve \eqref{eq:scheme}, with the time averages of $f$.
Then, for the solution $u$ of \eqref{eq:weak},
\begin{equation}\label{eq:strong-convergence}
 \norm{U_m-u}_{L^2(0,T;U)}\longrightarrow0,
 \qquad
 \sup_{0\le t\le T}\norm{U_m(t)-u(t)}_0\longrightarrow0.
\end{equation}
In addition, the total numerical loss tends to zero:
\begin{equation}\label{eq:loss-to-zero}
 \sum_{n=1}^{N_m}\left\{
   \norm{u_m^n-P_m^nu_m^{n-1}}_0^2+
   \norm{(I-P_m^n)u_m^{n-1}}_0^2\right\}
 \longrightarrow0.
\end{equation}
There is no restriction relating $N_m$ or the number of patch changes
to $h_m$, $\bar\eps_m$, or $\bar\ell_m$, beyond
\eqref{eq:parameters-to-zero}.
\end{theorem}

\begin{proof}
\emph{Initial approximation and compactness.}
The common recovery property of Lemma~\ref{lem:recovery} implies that,
for every $w\in V$, there are $w_m$ belonging to every $Z_m^n$ with
$w_m\to w$ in $U$. Since $V$ is dense in $H$ by definition, the
best-approximation property of $P_m^0$ gives
\begin{equation}\label{eq:initial-convergence}
 \norm{u_m^0-u_0}_0\longrightarrow0.
\end{equation}
Indeed, first approximate $u_0$ in $L^2$ by a fixed element of $V$,
and then use its common recovery sequence as a competitor for $P_m^0$.

The energy bound \eqref{eq:energybound} gives, along a subsequence,
\[
 U_m\rightharpoonup \widetilde u\quad\hbox{in }L^2(0,T;U),
 \qquad
 U_m\overset{*}{\rightharpoonup}\widetilde u
       \quad\hbox{in }L^\infty(0,T;L^2(\Omega)^2).
\]
By Corollary~\ref{cor:slip}, $\gamma_\Gamma U_m\to0$ strongly in
$L^2(0,T;L^2(\Gamma))$. The bounded trace operator therefore gives
$\widetilde u\in L^2(0,T;V)$.

\emph{The evolution equation from common test functions.}
Fix $w\in V$ and a common recovery sequence $w_m\to w$ in $U$.
Define the continuous, piecewise affine scalar function $g_m$ by its
nodal values $g_m(t_n)=\ip{u_m^n}{w_m}$. Lemma~\ref{lem:cancel} gives
\begin{equation}\label{eq:scalar-evolution}
 g_m'(t)=\dual{f_m(t)}{w_m}-a(U_m(t),w_m)
       \quad\hbox{for a.e. }t,
\end{equation}
where $f_m(t)=f_m^n$ on the $n$th time interval.
The derivatives $g_m'$ are uniformly bounded in $L^2(0,T)$, while
$g_m(0)\to\ip{u_0}{w}$. Thus $g_m$ is relatively compact in
$C([0,T])$. Also,
\begin{equation}\label{eq:scalar-reconstruction}
 \sup_{0\le t\le T}
 \left|\ip{U_m(t)}w-g_m(t)\right|
 \le C\norm{w-w_m}_0+
       \sqrt{\tau_{\max,m}}\norm{g_m'}_{L^2(0,T)}
 \longrightarrow0.
\end{equation}
Time averaging on partitions with maximum step tending to zero gives
$f_m\to f$ strongly in $L^2(0,T;U')$.
Passing to the limit in \eqref{eq:scalar-evolution}, first on a
countable dense family in $V$ and then by continuity, yields
\[
 \frac{d}{dt}\ip{\widetilde u(t)}w
   =\dual{f(t)}w-a(\widetilde u(t),w),\qquad
 \ip{\widetilde u(0)}w=\ip{u_0}w
       \quad(w\in V).
\]
Consequently $\partial_t\widetilde u\in L^2(0,T;V')$ and
$\widetilde u$ is the solution of \eqref{eq:weak}. Uniqueness identifies
$\widetilde u=u$. It also implies, for every fixed $w\in V$,
\begin{equation}\label{eq:uniform-moments}
 \sup_{0\le t\le T}
 \left|\ip{U_m(t)-u(t)}w\right|\longrightarrow0.
\end{equation}
The same assertion holds for every $w\in H$, by density and the uniform
bulk norm bound. The weak convergence and moment conclusions hold for
the whole sequence, since every subsequence has the same possible limit.

\emph{Strong convergence in the dissipative norm.}
The terminal moment convergence implies
\begin{equation}\label{eq:terminal-lower}
 \norm{u(T)}_0^2\le\liminf_m\norm{u_m^{N_m}}_0^2.
\end{equation}
This assertion does not require $u_m^{N_m}$ to lie in $H$: test against
elements of the dense subset $V\subset H$ and take the supremum over
unit bulk norm tests. Summing \eqref{eq:energy} gives
\begin{equation}\label{eq:terminal-discrete-energy}
\tfrac12\norm{u_m^{N_m}}_0^2
 +\int_0^T a(U_m,U_m)\,dt+\tfrac12 D_m
 =\tfrac12\norm{u_m^0}_0^2+\int_0^T\dual{f_m}{U_m}\,dt,
\end{equation}
where $D_m=\sum_{n=1}^{N_m}\norm{u_m^n-u_m^{n-1}}_0^2$.
The right-hand side tends to
$\tfrac12\norm{u_0}_0^2+\int_0^T\dual f u\,dt$:
use \eqref{eq:initial-convergence}, strong convergence of $f_m$, and
weak convergence of $U_m$ in $L^2(0,T;U)$. By
\eqref{eq:continuous-energy}, this limit is
$\tfrac12\norm{u(T)}_0^2+\int_0^T a(u,u)\,dt$.
Weak lower semicontinuity for the dissipation, \eqref{eq:terminal-lower},
and $D_m\ge0$ therefore force
\begin{equation}\label{eq:energy-component-convergence}
 \int_0^T a(U_m,U_m)\,dt\longrightarrow\int_0^T a(u,u)\,dt,
 \qquad
 \norm{u_m^{N_m}}_0\longrightarrow\norm{u(T)}_0,
 \qquad D_m\longrightarrow0.
\end{equation}
Since $a(v,v)=\nu\norm v_U^2$, weak convergence together with norm
convergence proves $U_m\to u$ in $L^2(0,T;U)$ by the Hilbert-space
criterion in \citet[Proposition 3.32]{brezis2011}.
Equation~\eqref{eq:lossdecomposition} then proves
\eqref{eq:loss-to-zero}.

There is no hidden terminal component orthogonal to $H$.
To see this explicitly, let $Q_H$ be the bulk orthogonal projection onto
$H$. Equation~\eqref{eq:uniform-moments} gives
$Q_Hu_m^{N_m}\rightharpoonup u(T)$ in $H$. Hence
\[
 \norm{u(T)}_0\le\liminf_m\norm{Q_Hu_m^{N_m}}_0
 \le\limsup_m\norm{Q_Hu_m^{N_m}}_0
 \le\lim_m\norm{u_m^{N_m}}_0=\norm{u(T)}_0.
\]
It follows that $Q_Hu_m^{N_m}\to u(T)$ strongly and
$\norm{(I-Q_H)u_m^{N_m}}_0\to0$.

\emph{Uniform convergence in the bulk norm.}
Strong convergence in $L^2(0,T;U)$ implies
\[
 a(U_m,U_m)\longrightarrow a(u,u)\quad\hbox{in }L^1(0,T),
 \qquad
 \dual{f_m}{U_m}\longrightarrow\dual f u
                  \quad\hbox{in }L^1(0,T).
\]
The corresponding cumulative integrals converge uniformly in their
upper limits. The discrete energy identity at any node, after discarding
the nonnegative accumulated loss, and the continuous energy identity
therefore give
\[
 \limsup_m\max_n
 \left(\norm{u_m^n}_0^2-\norm{u(t_n)}_0^2\right)\le0.
\]
By continuity of $u:[0,T]\to H$ and
$\tau_{\max,m}\to0$, this upper bound also holds with arbitrary
$t$ and $U_m(t)$. The image $u([0,T])$ is a compact subset of $H$.
Using a finite bulk-norm net for this image in
\eqref{eq:uniform-moments} proves
\[
 \sup_{0\le t\le T}
 \left|\ip{U_m(t)-u(t)}{u(t)}\right|\longrightarrow0.
\]
Finally, expand
\[
 \norm{U_m(t)-u(t)}_0^2
 =\norm{U_m(t)}_0^2-\norm{u(t)}_0^2
  -2\ip{U_m(t)-u(t)}{u(t)}.
\]
The preceding two bounds prove uniform bulk convergence.
\end{proof}

\begin{remark}[Why no remeshing count occurs]
The cancellation uses a fixed family of comparison functions common to
all spaces of one computation, not a bound for each mesh-transfer defect.
This differs from the projection-difference terms in
\citet[Theorems 3.1 and 3.4]{brenner2014} and the remeshing contributions
in \citet{gawlik2015}.
The dense family is supplied by the retained coarse grid and the collar
construction. A collection of unrelated shifted grids need not have such
a family. Thus Theorem~\ref{thm:convergence} does not assert convergence
for arbitrary stable interpolations or for arbitrary changing spaces.
\end{remark}

\section{A quantitative estimate for piecewise smooth solutions}\label{sec:rates}
We next give an a priori bound for a more regular solution. The estimate
is in the retained coarse mesh size; it is not an adaptive optimality
statement. The comparison-function and residual-energy strategy is standard;
compare the dynamic-mesh Stokes error analysis in
\citet[Section 3.1]{brenner2014}. The specific additional ingredient here is
one constructed comparison operator shared by all admissible spaces, so
that its mesh-change residual vanishes exactly. Write
\[
 Y=W^{3,\infty}(B)^2\times W^{3,\infty}(F)^2,
 \qquad
 \norm v_Y=\norm{v|_B}_{W^{3,\infty}(B)}
               +\norm{v|_F}_{W^{3,\infty}(F)}.
\]
The notation $u\in H^1(0,T;Y)$ below means a Bochner absolutely
continuous function whose value and time derivative have square-integrable
$Y$ norms. In particular $u$ has a continuous representative with values
in $Y$.

\begin{theorem}[Coarse-grid energy error bound]\label{thm:rate}
Assume the geometry and exact-integration discretization of the preceding
sections. Suppose the target velocity satisfies
\[
 u\in H^1(0,T;Y)\cap H^1(0,T;V).
\]
Suppose also that there is
$\lambda\in L^2(0,T;L^2(\Gamma)^2)$ such that, for almost every $t$,
\begin{equation}\label{eq:traction-identity}
 \ip{\partial_tu(t)}v+a(u(t),v)
       +\int_\Gamma\lambda(t)\cdot\gamma_\Gamma v\,ds
 =\dual{f(t)}v\qquad(v\in U).
\end{equation}
This assumption specifies the regularity of the continuous reaction; it
does not impose an inf--sup condition on the discrete multiplier.
For sufficiently small $h_m+\bar\eps_m$, the numerical velocity satisfies
\begin{align}
 &\max_{0\le n\le N_m}\norm{u_m^n-u(t_n)}_0
 +\left(\sum_{n=1}^{N_m}\tau_m^n
                   \norm{u_m^n-u(t_n)}_U^2\right)^{1/2}
 \nonumber\\
 &\quad\le C_{\nu,T,\Gamma,\rho}
 \left[
   \sqrt{h_m+\bar\eps_m}\,
       \bigl(\norm u_{L^\infty(0,T;Y)}
                    +\norm{\partial_tu}_{L^2(0,T;Y)}\bigr)
 \right.\nonumber\\
 &\qquad\left.
  +(\sqrt{\bar\eps_m}+\sqrt{\bar\ell_m})
                     \norm\lambda_{L^2(0,T;L^2(\Gamma))}
  +\tau_{\max,m}\norm{\partial_tu}_{L^2(0,T;U)}
 \right].\label{eq:rate}
\end{align}
The constant is independent of the selected refined cells, their relative
positions to $\Gamma$, the number of time steps, and the number of
refinement or coarsening events. For fixed solution norms, the right-hand
side is $O(\sqrt{h_m}+\sqrt{\bar\eps_m}
+\sqrt{\bar\ell_m}+\tau_{\max,m})$.
\end{theorem}

\begin{proof}
We suppress the computation index $m$. Let
$L_h=Q_{h,\bar\eps}:V\cap Y\to K_{h,\bar\eps}$ be the fixed linear comparison operator constructed
in Lemma~\ref{lem:collar}, with $K_{h,\bar\eps}\subset Z^n$ for every $n$. Put
\[
 z(t)=L_hu(t),\qquad \eta(t)=u(t)-z(t),\qquad
 e^n=u^n-z(t_n),\qquad d=h+\bar\eps.
\]
The same, time-independent operator is used throughout this computation.
The quantitative collar bound and its application to $\partial_tu$ give
\begin{equation}\label{eq:comparison-errors}
 \norm\eta_{L^\infty(0,T;U)}
       \le C\sqrt d\,\norm u_{L^\infty(0,T;Y)},\qquad
 \norm{\partial_t\eta}_{L^2(0,T;U)}
       \le C\sqrt d\,\norm{\partial_tu}_{L^2(0,T;Y)}.
\end{equation}
Here differentiation commutes with $L_h$ because it is a fixed linear
map. This is precisely where using a different comparison function after
each mesh change would introduce an additional term.

Let $\ubar^n$ and $\bar\lambda^n$ denote the exact time averages on
$(t_{n-1},t_n)$. Time averaging \eqref{eq:traction-identity} and
subtracting the resulting identity from \eqref{eq:scheme}, using
$P^nz(t_{n-1})=z(t_{n-1})$, gives
\begin{equation}\label{eq:error-equation}
 \ip{(e^n-P^ne^{n-1})/\tau_n}{v_h}+a(e^n,v_h)
    =\mathcal R_n(v_h)\qquad(v_h\in Z^n),
\end{equation}
where
\begin{align}
 \mathcal R_n(v_h)
  ={}&\ip{\tau_n^{-1}\int_{t_{n-1}}^{t_n}
                    \partial_t\eta(t)\,dt}{v_h}
       +a(\eta(t_n),v_h)\nonumber\\
    &+a(\ubar^n-u(t_n),v_h)
       +\int_\Gamma\bar\lambda^n\cdot\gamma_\Gamma v_h\,ds.
       \label{eq:residual}
\end{align}
All four residuals have a specified origin: comparison differentiation,
spatial comparison, time averaging, and the physical boundary reaction.
There is no remeshing residual.

Use $\norm v_a=\sqrt{a(v,v)}=\sqrt\nu\norm v_U$, and let $C_P$ be a
Poincare constant for $\Omega$. Lemma~\ref{lem:trace} gives
$|\mathcal R_n(v_h)|\le r_n\norm{v_h}_a$, with
\begin{align}
 r_n={}&\frac{C_P}{\sqrt\nu}
       \norm{\tau_n^{-1}\int_{t_{n-1}}^{t_n}
                    \partial_t\eta\,dt}_0
       +\sqrt\nu\norm{\eta(t_n)}_U\nonumber\\
    &+\sqrt\nu\norm{\ubar^n-u(t_n)}_U
       +\frac{C_\Gamma}{\sqrt\nu}
          (\sqrt{\eps_n}+\sqrt{\ell_n})
                           \norm{\bar\lambda^n}_{L^2(\Gamma)}.
                           \label{eq:residual-bound}
\end{align}
Test \eqref{eq:error-equation} with $e^n$, use orthogonal-projection
contractivity, and apply Young's inequality. This yields
\[
 \norm{e^n}_0^2-\norm{e^{n-1}}_0^2
       +\tau_n\norm{e^n}_a^2\le\tau_nr_n^2.
\]
Therefore
\begin{equation}\label{eq:error-stability}
 \max_n\norm{e^n}_0^2+\sum_n\tau_n\norm{e^n}_a^2
 \le2\left(\norm{e^0}_0^2+\sum_n\tau_nr_n^2\right).
\end{equation}
The initialization is compatible with the common comparison:
$e^0=P^0u_0-z(0)=P^0\eta(0)$, so
$\norm{e^0}_0\le\norm{\eta(0)}_0$.

Jensen's inequality controls the averaged $\partial_t\eta$ and
$\bar\lambda^n$ terms. For the time residual, the fundamental theorem of
calculus and Cauchy--Schwarz give
\begin{equation}\label{eq:time-residual}
 \sum_n\tau_n\norm{\ubar^n-u(t_n)}_U^2
 \le\tau_{\max}^2\norm{\partial_tu}_{L^2(0,T;U)}^2.
\end{equation}
Indeed, on a single interval the norm of
$u(t_n)-\ubar^n$ is at most
$\sqrt{\tau_n}\norm{\partial_tu}_{L^2(t_{n-1},t_n;U)}$.
Squaring the four terms of \eqref{eq:residual-bound}, using
$(x_1+\cdots+x_4)^2\le4\sum_i x_i^2$, and then applying
\eqref{eq:comparison-errors} proves
\begin{align*}
 \sum_n\tau_nr_n^2\le C_{\nu,\Gamma}\bigl[
 &d\{T\norm u_{L^\infty(0,T;Y)}^2
                      +\norm{\partial_tu}_{L^2(0,T;Y)}^2\}
  +\tau_{\max}^2\norm{\partial_tu}_{L^2(0,T;U)}^2\\
 &+(\sqrt{\bar\eps}+\sqrt{\bar\ell})^2
                   \norm\lambda_{L^2(0,T;L^2(\Gamma))}^2\bigr].
\end{align*}
Insert this into \eqref{eq:error-stability}, take square roots, and use
$u^n-u(t_n)=e^n-\eta(t_n)$ and Poincare's inequality. This proves
\eqref{eq:rate}.
\end{proof}

\begin{remark}[Nodal and continuous-time error norms]
The same right-hand side as in \eqref{eq:rate}, with a changed constant,
controls $\norm{U_m-u}_{L^2(0,T;U)}$, since
\[
 \sum_n\int_{t_{n-1}}^{t_n}\norm{u(t_n)-u(t)}_U^2\,dt
 \le\tau_{\max,m}^2\norm{\partial_tu}_{L^2(0,T;U)}^2.
\]
The first term in \eqref{eq:rate} is a maximum over time nodes. For the
piecewise constant $U_m$, an $L^\infty(0,T;L^2)$ error estimate includes
the additional bound
$\sqrt{\tau_{\max,m}}\norm{\partial_tu}_{L^2(0,T;L^2)}$.
For a first-order bound on that interpolation term, one can assume
$\partial_tu\in L^\infty(0,T;L^2)$.
The qualitative uniform convergence in Theorem~\ref{thm:convergence}
does not require this stronger regularity.
\end{remark}

\section{Prescribed rotation with fixed immersed geometry}
\label{sec:fixed-geometry}

The position of an immersed interface need not change when the material
on it moves. A disk rotating about its fixed center is a useful example:
its Eulerian boundary remains fixed, but its no-slip velocity is
nonzero and may vary in time. We prove an extension for this problem.
The common homogeneous comparison family from Section~\ref{sec:spaces}
is retained, and a second, explicitly constructed coarse-grid function
provides an exact lifting of every regularized boundary constraint.
Prescribed rigid motion in fictitious-domain formulations predates this
construction \citep{glowinski1997,kallemov2016}. The point here is the
simultaneous feasibility of one coarse lift for every admitted refinement,
regularization width and surface partition.

\subsection{An exact common lifting}
Let $B=\{x:|x-c|<R\}\Subset\Omega$ be a disk. Write
\[
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 r(x)=J(x-c),\qquad \omega\in H^1(0,T).
\]
Thus the prescribed boundary velocity is $\omega(t)r$; positive
$\omega$ means counterclockwise rotation. Choose $d_*>0$ and
$\chi\in C_c^5(\Omega)$ such that $\chi=1$ on the open
$d_*$-neighborhood of $\overline B$. Set
\begin{equation}\label{eq:rotation-lift}
 \psi(x)=-\tfrac12\chi(x)|x-c|^2,
 \qquad g=\curl\psi,\qquad g_h=\curl I_h\psi.
\end{equation}
The sign is consistent with
$\curl\psi=(\partial_y\psi,-\partial_x\psi)$:
$g=r$ wherever $\chi=1$. The cutoff and $d_*$ are fixed independently
of the mesh and of the regularization parameters. The stated $C^5$
regularity suffices for $\psi\in H^4$ and $g\in W^{3,\infty}$;
a $C^\infty$ cutoff is also admissible. This includes the piecewise
polynomial $C^5$ cutoff used in the numerical verification.

\begin{lemma}[Common exact rotation lift]\label{lem:rotation-lift}
Suppose
\begin{equation}\label{eq:rotation-collar-condition}
 \bar\eps+\sqrt2h<d_*.
\end{equation}
Then $g_h\in\curl S_h\subset X_{h,\mathcal A}$ for every admissible
refinement patch, and
\begin{align}
 g_h&=r\quad\hbox{on }B\hbox{ and on every regularization support
 centered on }\Gamma,\nonumber\\
 \gamma_\Gamma g_h&=r,
 \qquad J_\eps g_h=r\quad(0<\eps\le\bar\eps),
 \label{eq:rotation-exact-trace}\\
 \norm{g_h-g}_{H^1(\Omega)}&\le C_g h^2.
 \label{eq:rotation-lift-error}
\end{align}
Consequently the nonempty affine constraint space is exactly
\begin{equation}\label{eq:rotation-affine-space}
 \begin{split}
 \omega_n g_h+Z^n
 =\{v_h\in X_{h,\mathcal A^n}:\ &
 \Pi_{\mathcal P^n}(J_{\eps_n}v_h-\omega_n r)=0\},\qquad
 \omega_n=\omega(t_n).
 \end{split}
\end{equation}
These assertions require neither independence nor an inf--sup bound
for the surface constraints.
\end{lemma}
\begin{proof}
Every coarse cell meeting the $\bar\eps$-neighborhood of $\Gamma$
lies inside the $(\bar\eps+\sqrt2h)$-neighborhood of $\overline B$.
The same is true of every coarse cell meeting $B$. On these cells,
$\psi=-|x-c|^2/2$, and bicubic Hermite interpolation reproduces this
quadratic polynomial exactly. This proves the first assertion and
the physical trace equality. All relevant kernel supports are inside
$\Omega$, so zero extension does not change the convolution there.
Normalization and evenness of $\rho$ imply
$\int\rho_\eps(z)\,dz=1$ and $\int z\rho_\eps(z)\,dz=0$. Hence, for
$x\in\Gamma$,
\[
 J_\eps g_h(x)
   =\int\rho_\eps(z)r(x-z)\,dz
   =r(x)-J\int z\rho_\eps(z)\,dz=r(x).
\]
This is affine reproduction by zeroth and first kernel moments, the
continuum counterpart of the familiar IB moment conditions
\citep{peskin2002,liumori2012}; the displayed equality proves the exact
property needed for our lift without a discrete-delta convergence theorem.
The interpolation estimate \eqref{eq:BFS-interpolation}, applied to
the fixed smooth $\psi$, gives \eqref{eq:rotation-lift-error}.
Finally subtracting $\omega_n g_h$ from either side of
\eqref{eq:rotation-affine-space} gives exactly the homogeneous
constraint defining $Z^n$.
\end{proof}

\subsection{Continuous and discrete centered equations}
Subtracting a lift is the standard reduction of nonhomogeneous essential
boundary data to a homogeneous variational problem; see, for example,
\citet[Chapter 33]{ern2021ii} for its elliptic form.
The time-dependent load and the common discrete lift needed here are
specified explicitly below, rather than inferred from that elliptic result.
Let $f\in L^2(0,T;U')$, and prescribe initial data in the form
$u_0=\omega(0)g+w_0$, where $w_0\in H$. Define
\begin{equation}\label{eq:rotation-continuous-load}
 \dual{\mathcal F(t)}v
 =\dual{f(t)}v-\omega'(t)\ip gv-\omega(t)a(g,v),
 \qquad v\in U.
\end{equation}
This functional belongs to $L^2(0,T;U')$. Let $w$ be the solution of
\eqref{eq:weak} with initial value $w_0$ and load $\mathcal F$, and set
\begin{equation}\label{eq:rotation-continuous-solution}
 G(t)=\omega(t)g,\qquad u(t)=w(t)+G(t).
\end{equation}
Then $u\in G+L^2(0,T;V)$, $u\in C([0,T];L^2)$,
$\gamma_\Gamma u=\omega r$ almost everywhere in time, and
\[
 \dual{\partial_tu}v+a(u,v)=\dual f v\qquad(v\in V).
\]
Conversely any solution in this affine class has the stated form by
subtracting $G$. Existence and uniqueness therefore follow from the
homogeneous problem, without solving a time-dependent lifting problem.

Initialize by the true affine projection of the physical initial data:
\begin{equation}\label{eq:rotation-initialization}
 \begin{split}
 u_h^0&=\omega_0g_h+P^0(u_0-\omega_0g_h),\\
 w_h^0&=P^0\bigl(w_0+\omega_0(g-g_h)\bigr).
 \end{split}
\end{equation}
The difference from the centered initialization $P^0w_0$ is bounded
by $C_gh^2|\omega_0|$ in the bulk norm. One may instead use that
centered initialization; all results below remain valid and the
initial perturbation in their proofs is then zero. Put
\[
 \delta\omega_n=\frac{\omega_n-\omega_{n-1}}{\tau_n}
        =\frac1{\tau_n}\int_{t_{n-1}}^{t_n}\omega'(t)\,dt,
 \qquad
 \bar\omega_n=\frac1{\tau_n}\int_{t_{n-1}}^{t_n}\omega(t)\,dt.
\]
The centered backward Euler scheme is
\begin{align}
 w_h^n&\in Z^n,\qquad u_h^n=w_h^n+\omega_ng_h,\nonumber\\
 \ip{(w_h^n-P^nw_h^{n-1})/\tau_n}{v_h}+a(w_h^n,v_h)
  &=\dual{\mathcal F_h^n}{v_h}\quad(v_h\in Z^n),
 \label{eq:rotation-scheme}\\
 \dual{\mathcal F_h^n}v
  &=\dual{f^n}v-\delta\omega_n\ip{g_h}v-\omega_n a(g_h,v).
 \label{eq:rotation-discrete-load}
\end{align}
The velocity exists uniquely by positive definiteness on $Z^n$.
It satisfies the exact nonhomogeneous moment constraints
\eqref{eq:rotation-affine-space} at every time level. Although $g_h$
belongs to every unconstrained Cartesian space, it generally does
\emph{not} belong to $Z^n$; no identity $P^ng_h=g_h$ is used.

\begin{remark}[Affine projection and a potentially inconsistent reset]
\label{rem:rotation-transfer}
For a fixed step the genuine $L^2$ projection onto the current affine
space is
\[
 \mathcal P_n^{\rm aff}q
    =\omega_ng_h+P^n(q-\omega_ng_h).
\]
Orthogonality gives
$\ip{\mathcal P_n^{\rm aff}q-q}{v_h}=0$ for every $v_h\in Z^n$.
Consequently \eqref{eq:rotation-scheme} is equivalent to the physical
velocity equation
\[
 \ip{(u_h^n-\mathcal P_n^{\rm aff}u_h^{n-1})/\tau_n}{v_h}
       +a(u_h^n,v_h)=\dual{f^n}{v_h},\qquad v_h\in Z^n.
\]
Indeed, writing $u_h^n=w_h^n+\omega_ng_h$ in this identity produces
$\delta\omega_n\ip{g_h}{v_h}$ in addition to the centered difference,
which moves to the right-hand side of
\eqref{eq:rotation-discrete-load}. A true affine projection therefore
retains the prescribed acceleration.

It is different from the lift-reset map
\[
 \mathcal R_nq=\omega_ng_h+P^n(q-\omega_{n-1}g_h),
 \qquad
 \mathcal P_n^{\rm aff}q
       =\mathcal R_nq-\tau_n\delta\omega_nP^ng_h.
\]
Replacing the affine projection by $\mathcal R_n$ in the displayed
physical equation, without a compensating acceleration term, omits
$-\delta\omega_n\ip{g_h}{v_h}$ from the centered load. It therefore
defines a different evolution when that functional is nonzero.
The centered formulation specifies the transfer and the lifting
derivative unambiguously.
\end{remark}

\subsection{Centered energy and the physical boundary defect}
Let
\[
 \mathcal D_\omega
 =\norm{w_0}_0+\norm f_{L^2(0,T;U')}
       +\norm{\omega'}_{L^2(0,T)}+\norm\omega_{L^\infty(0,T)}.
\]
Constants below may depend on the fixed lifting, $\nu$, and $T$, but
not on the patch history, panel partitions, regularization widths, or
the number of time steps.

\begin{proposition}[Centered energy and unchanged interface order]
\label{prop:rotation-energy}
At every step of \eqref{eq:rotation-scheme},
\begin{align}
 &\norm{w_h^n}_0^2-\norm{w_h^{n-1}}_0^2
   +\norm{w_h^n-w_h^{n-1}}_0^2+2\tau_na(w_h^n,w_h^n)
 \nonumber\\
 &\qquad=2\tau_n\bigl\{\dual{f^n}{w_h^n}
          -\delta\omega_n\ip{g_h}{w_h^n}
          -\omega_n a(g_h,w_h^n)\bigr\}.
 \label{eq:rotation-energy}
\end{align}
The increment has the orthogonal decomposition
\begin{equation}\label{eq:rotation-loss}
 \norm{w_h^n-w_h^{n-1}}_0^2
 =\norm{w_h^n-P^nw_h^{n-1}}_0^2
      +\norm{(I-P^n)w_h^{n-1}}_0^2.
\end{equation}
Moreover,
\begin{equation}\label{eq:rotation-energy-bound}
 \max_n\norm{w_h^n}_0^2
   +\sum_n\tau_n\norm{w_h^n}_U^2
   +\sum_n\norm{w_h^n-w_h^{n-1}}_0^2
 \le C\mathcal D_\omega^2.
\end{equation}
Let $U_h(t)=u_h^n$, $W_h(t)=w_h^n$, and $\omega_\tau(t)=\omega_n$
on $(t_{n-1},t_n]$. Then
\begin{align}
 \norm{\gamma_\Gamma U_h-\omega_\tau r}_{L^2(0,T;L^2(\Gamma))}
 &\le C(\sqrt{\bar\eps}+\sqrt{\bar\ell})\mathcal D_\omega,
 \label{eq:rotation-slip-nodal}\\
 \norm{\gamma_\Gamma U_h-\omega r}_{L^2(0,T;L^2(\Gamma))}
 &\le C(\sqrt{\bar\eps}+\sqrt{\bar\ell})\mathcal D_\omega
   +\tau_{\max}\norm r_{L^2(\Gamma)}\norm{\omega'}_{L^2(0,T)}.
 \label{eq:rotation-slip-continuous}
\end{align}
In particular there is no spatial lifting-error term in these trace
bounds.
\end{proposition}
\begin{proof}
Test \eqref{eq:rotation-scheme} with $w_h^n$. Projection orthogonality
and the polarization identity give \eqref{eq:rotation-energy}, and
the two components in \eqref{eq:rotation-loss} are orthogonal.
The lift estimate gives a uniform bound on $\norm{g_h}_U$ and
$\norm{g_h}_0$. Jensen's inequality and Poincare's inequality imply
\[
 \left(\sum_n\tau_n\norm{\mathcal F_h^n}_{U'}^2\right)^{1/2}
 \le \norm f_{L^2(0,T;U')}
       +C_P\norm{g_h}_0\norm{\omega'}_{L^2(0,T)}
       +\nu\sqrt T\norm{g_h}_U\norm\omega_{L^\infty(0,T)}.
\]
The initial norm is at most
$\norm{w_0}_0+C_gh^2|\omega_0|$. Summation of the energy identity and
Young's inequality now prove \eqref{eq:rotation-energy-bound}. Since
$\gamma_\Gamma U_h-\omega_\tau r=\gamma_\Gamma W_h$ exactly,
Lemma~\ref{lem:trace} and the centered energy bound prove
\eqref{eq:rotation-slip-nodal}. Finally the fundamental theorem of
calculus and Cauchy--Schwarz give
\begin{equation}\label{eq:omega-time-bounds}
 \norm{\omega_\tau-\omega}_{L^2(0,T)}
       \le\tau_{\max}\norm{\omega'}_{L^2(0,T)},\qquad
 \norm{\omega_\tau-\omega}_{L^\infty(0,T)}
       \le\sqrt{\tau_{\max}}\norm{\omega'}_{L^2(0,T)}.
\end{equation}
The triangle inequality proves \eqref{eq:rotation-slip-continuous}.
\end{proof}

\begin{proposition}[Background kinetic energy and constraint work]
\label{prop:rotation-background-energy}
Set $G_h^n=\omega_ng_h$ and define the work functional at the computed
velocity by
\begin{equation}\label{eq:rotation-constraint-work}
 \mathcal W_\Gamma^n
 =\ip{(u_h^n-u_h^{n-1})/\tau_n}{G_h^n}
       +a(u_h^n,G_h^n)-\dual{f^n}{G_h^n}.
\end{equation}
Then the physical-velocity variable satisfies the exact
background-domain identity
\begin{align}
 &\norm{u_h^n}_0^2-\norm{u_h^{n-1}}_0^2
   +\norm{u_h^n-u_h^{n-1}}_0^2+2\tau_na(u_h^n,u_h^n)
 \nonumber\\
 &\qquad=2\tau_n\dual{f^n}{u_h^n}
                   +2\tau_n\mathcal W_\Gamma^n.
 \label{eq:rotation-background-energy}
\end{align}
The value of $\mathcal W_\Gamma^n$ is unchanged if $G_h^n$ is
replaced by any other lift in the same current affine constraint
space. If a multiplier formulation is used with sign convention
\begin{equation}\label{eq:rotation-mixed-residual}
 \ip{(u_h^n-u_h^{n-1})/\tau_n}{v_h}+a(u_h^n,v_h)
       +b_{\eps_n}(v_h,\lambda_h^n)=\dual{f^n}{v_h}
       \quad(v_h\in X_{h,\mathcal A^n}),
\end{equation}
then $\mathcal W_\Gamma^n=-b_{\eps_n}(G_h^n,\lambda_h^n)$.
This scalar is unique even if the multiplier is not.
\end{proposition}
\begin{proof}
Let
\[
 R_n(v)=\ip{(u_h^n-u_h^{n-1})/\tau_n}v
                  +a(u_h^n,v)-\dual{f^n}v.
\]
The centered scheme and projection orthogonality give $R_n(v_h)=0$
for $v_h\in Z^n$. Since $u_h^n-G_h^n=w_h^n\in Z^n$,
$R_n(u_h^n)=R_n(G_h^n)=\mathcal W_\Gamma^n$. Multiplication by
$2\tau_n$ and the polarization identity prove
\eqref{eq:rotation-background-energy}. Any two lifts in the current
affine space differ by an element of $Z^n$, on which $R_n$ vanishes,
proving lifting independence. In finite dimensions, $R_n|_{Z^n}=0$
also implies that $-R_n$ is in the range of the transpose of the
constraint map. Hence a multiplier satisfying
\eqref{eq:rotation-mixed-residual} exists, without a row-rank
assumption. Testing that equation with $G_h^n$ gives the stated
formula. The difference of two such multipliers pairs to zero with
every vector in $X_{h,\mathcal A^n}$, including $G_h^n$, so it cannot
change $\mathcal W_\Gamma^n$.
\end{proof}

\subsection{Reduction to the homogeneous convergence theorem}
The discrete load in \eqref{eq:rotation-discrete-load} is not exactly
the time average of \eqref{eq:rotation-continuous-load}. The next
estimate controls this difference independently of the mesh history.

\begin{lemma}[Lifting load perturbation]\label{lem:rotation-load}
Let $\overline{\mathcal F}^{\,n}$ denote the exact time average of
$\mathcal F$ on the $n$th interval, and put
$\mathcal E_h^n=\mathcal F_h^n-\overline{\mathcal F}^{\,n}$. Then
\begin{align}
 \dual{\mathcal E_h^n}v
  ={}&-\delta\omega_n\ip{g_h-g}v
       -\omega_n a(g_h-g,v)
       -(\omega_n-\bar\omega_n)a(g,v),
 \label{eq:rotation-load-defect}\\
 \left(\sum_n\tau_n\norm{\mathcal E_h^n}_{U'}^2\right)^{1/2}
 &\le C\left[
 h^2\{\norm{\omega'}_{L^2(0,T)}+\norm\omega_{L^\infty(0,T)}\}
       +\tau_{\max}\norm{\omega'}_{L^2(0,T)}\right].
 \label{eq:rotation-load-bound}
\end{align}
\end{lemma}
\begin{proof}
Time averaging \eqref{eq:rotation-continuous-load} and subtracting
gives \eqref{eq:rotation-load-defect}. Its first two terms are bounded
in $U'$ by
$C_Ph^2C_g|\delta\omega_n|$ and
$\nu C_gh^2|\omega_n|$. For the last term use
\[
 \sum_n\tau_n|\omega_n-\bar\omega_n|^2
       \le\tau_{\max}^2\norm{\omega'}_{L^2(0,T)}^2,
\]
which follows interval by interval from the fundamental theorem of
calculus, as in \eqref{eq:time-residual}. Jensen's inequality for
$\delta\omega_n$, the bound
$\sum_n\tau_n|\omega_n|^2\le T\norm\omega_{L^\infty}^2$, and the
triangle inequality in the weighted sequence norm prove the result.
\end{proof}

\begin{theorem}[Strong convergence for prescribed fixed-disk rotation]
\label{thm:rotation-convergence}
Let $f\in L^2(0,T;U')$, $\omega\in H^1(0,T)$, and $w_0\in H$.
Use the common lift and initialization \eqref{eq:rotation-initialization}.
Suppose
\eqref{eq:parameters-to-zero} holds and, for all sufficiently large
$m$, \eqref{eq:rotation-collar-condition} holds. The admissible patch,
kernel width, and surface panel partition may change at every step.
Then the physical velocities satisfy
\begin{equation}\label{eq:rotation-convergence}
 \norm{U_m-u}_{L^2(0,T;U)}\longrightarrow0,
 \qquad \sup_{0\le t\le T}\norm{U_m(t)-u(t)}_0\longrightarrow0.
\end{equation}
Also the sum of the two centered losses in
\eqref{eq:rotation-loss} tends to zero. None of these statements
requires a regular interface multiplier or a restriction on the number
of mesh changes.
\end{theorem}
\begin{proof}
For each run let $y_h^n\in Z^n$ solve the homogeneous scheme
\eqref{eq:scheme} with initial value $P^0w_0$ and exact averaged load
$\overline{\mathcal F}^{\,n}$. Theorem~\ref{thm:convergence} applies
to this auxiliary computation and the fixed continuous data
$(w_0,\mathcal F)$. Its reconstruction $Y_m$ converges strongly to
$w$ in both norms stated in \eqref{eq:strong-convergence}, and its
total loss tends to zero.

Set $e_h^n=w_h^n-y_h^n$. Subtraction gives
\[
 \ip{(e_h^n-P^ne_h^{n-1})/\tau_n}{v_h}+a(e_h^n,v_h)
       =\dual{\mathcal E_h^n}{v_h},\qquad
 e_h^0=\omega_0P^0(g-g_h).
\]
The same energy argument as in Proposition~\ref{prop:energy} yields
\begin{equation}\label{eq:rotation-perturbation-stability}
 \max_n\norm{e_h^n}_0^2
 +\sum_n\tau_n\norm{e_h^n}_U^2
 +\sum_n\norm{e_h^n-e_h^{n-1}}_0^2
 \le C_\nu\left(\norm{e_h^0}_0^2
               +\sum_n\tau_n\norm{\mathcal E_h^n}_{U'}^2\right).
\end{equation}
The initial error is at most $C_gh^2|\omega_0|$, and
Lemma~\ref{lem:rotation-load} makes the remaining term tend to zero.
Thus $W_m\to w$ in $L^2(0,T;U)$ and uniformly in the bulk norm.
Moreover,
\[
 \sum_n\norm{w_h^n-w_h^{n-1}}_0^2
 \le2\sum_n\norm{y_h^n-y_h^{n-1}}_0^2
       +2\sum_n\norm{e_h^n-e_h^{n-1}}_0^2\longrightarrow0,
\]
which gives the centered loss assertion by
\eqref{eq:rotation-loss}.

Finally $U_m=W_m+\omega_{\tau_m}g_{h_m}$, whereas $u=w+\omega g$.
The lifting difference satisfies
\[
 \norm{\omega_{\tau_m}g_{h_m}-\omega g}_{L^2(0,T;U)}
 \le \sqrt T\norm\omega_{L^\infty}\norm{g_{h_m}-g}_U
       +\norm{\omega_{\tau_m}-\omega}_{L^2(0,T)}\norm g_U,
\]
and its supremum bulk norm is bounded by
\[
 \norm\omega_{L^\infty}\norm{g_{h_m}-g}_0
       +\norm{\omega_{\tau_m}-\omega}_{L^\infty(0,T)}\norm g_0.
\]
Equations~\eqref{eq:rotation-lift-error} and
\eqref{eq:omega-time-bounds} show that both expressions tend to zero.
This proves \eqref{eq:rotation-convergence}, including time zero with
the specified initialization.
\end{proof}

\subsection{Quantitative velocity estimate}
Suppose in addition that
$w=u-\omega g\in H^1(0,T;Y)\cap H^1(0,T;V)$ and that
$\lambda\in L^2(0,T;L^2(\Gamma)^2)$ satisfies
\begin{equation}\label{eq:rotation-reaction-identity}
 \ip{\partial_tu}v+a(u,v)+\int_\Gamma\lambda\cdot\gamma_\Gamma v\,ds
        =\dual f v\qquad(v\in U)
\end{equation}
almost everywhere. Define
\begin{align*}
 \mathcal B_m(w,\lambda)={}&
 \sqrt{h_m+\bar\eps_m}
       \bigl(\norm w_{L^\infty(0,T;Y)}
                    +\norm{\partial_tw}_{L^2(0,T;Y)}\bigr)\\
 &+(\sqrt{\bar\eps_m}+\sqrt{\bar\ell_m})
                    \norm\lambda_{L^2(0,T;L^2(\Gamma))}
       +\tau_{\max,m}\norm{\partial_tw}_{L^2(0,T;U)}.
\end{align*}

\begin{theorem}[Energy error with a prescribed rotation lift]
\label{thm:rotation-rate}
Under the preceding regularity and geometric assumptions,
\begin{align}
 &\max_n\norm{u_m^n-u(t_n)}_0
       +\left(\sum_n\tau_m^n\norm{u_m^n-u(t_n)}_U^2\right)^{1/2}
 \nonumber\\
 &\quad\le C\left[
 \mathcal B_m(w,\lambda)
   +h_m^2\{\norm\omega_{L^\infty(0,T)}
                       +\norm{\omega'}_{L^2(0,T)}\}
   +\tau_{\max,m}\norm{\omega'}_{L^2(0,T)}\right].
 \label{eq:rotation-rate}
\end{align}
The constant may depend on the fixed smooth lift, but is independent
of the refinement history and of the number of mesh changes.
\end{theorem}
\begin{proof}
Subtracting the exact lift from
\eqref{eq:rotation-reaction-identity} gives
\[
 \ip{\partial_tw}v+a(w,v)
       +\int_\Gamma\lambda\cdot\gamma_\Gamma v\,ds
       =\dual{\mathcal F}v\qquad(v\in U).
\]
Thus Theorem~\ref{thm:rate} applies to the auxiliary velocities $y_h^n$
used in the preceding proof, with solution $w$, load $\mathcal F$,
and the same $\lambda$. It bounds their nodal and dissipative error
by $C\mathcal B_m(w,\lambda)$. The initial perturbation is at most
$C_gh^2|\omega_0|$. Equations
\eqref{eq:rotation-perturbation-stability} and
\eqref{eq:rotation-load-bound} bound $w_h^n-y_h^n$ by the remaining
terms in \eqref{eq:rotation-rate}. At each node,
\[
 u_h^n-u(t_n)
       =(y_h^n-w(t_n))+(w_h^n-y_h^n)+\omega_n(g_h-g).
\]
The last term has maximum bulk norm at most
$C_gh^2\norm\omega_{L^\infty}$ and weighted $U$ norm at most
$C_gh^2\sqrt T\norm\omega_{L^\infty}$.
The triangle inequality proves the estimate.
\end{proof}

The same right-hand side, with a changed constant, controls
$\norm{U_m-u}_{L^2(0,T;U)}$: the temporal reconstruction error is at
most $\tau_{\max,m}\norm{\partial_tu}_{L^2(0,T;U)}$, and
$\partial_tu=\partial_tw+\omega'g$. As in the homogeneous theorem,
a supremum-in-time error for the piecewise constant reconstruction
additionally incurs an $O(\sqrt{\tau_{\max,m}})$ term under the
stated $H^1$ time regularity; the nodal first-order time estimate in
\eqref{eq:rotation-rate} does not assert a first-order bound for that
reconstruction norm.

\subsection{Rigid interior interpretation and the scope of the energy law}
The affine background-domain problem describes a rigidly rotating
interior at the continuum level if the interior data are chosen
consistently. Specifically suppose
\[
 u_0|_B=\omega(0)r,\qquad
 \dual{f(t)}v=\omega'(t)\ip rv_{L^2(B)}
\]
for every divergence-free $v\in H^1_0(B)^2$, extended by zero to
$\Omega$. A bulk force equal to $\omega'r$ in $B$ is one such choice.
Then $u|_B=\omega r$. To see this, use those interior test functions
in the equation for $w=u-\omega g$. Since $g=r$ in $B$ and $r$ is
affine,
\[
 a_B(r,v)=\nu\int_B\nabla r:\nabla v=0
 \qquad(v\in H^1_0(B)^2).
\]
Thus $w|_B$ has zero trace, zero initial data, and satisfies the
homogeneous interior Stokes evolution. Its energy identity gives
$w|_B=0$. This is a property of the limiting problem; the regularized
discrete solution is not asserted to be exactly rigid inside $B$
at a finite resolution.

Equation~\eqref{eq:rotation-energy} is an exact energy law for the
centered velocity, whereas \eqref{eq:rotation-background-energy}
identifies the work of the prescribed discrete constraint in the
background kinetic-energy balance. The latter is not automatically
an exterior-fluid torque law. The interior kinetic energy and its
matching body-force work must be identified when passing from the
background domain to the physical fluid, and a physical torque
requires the appropriate exterior stress and its approximation.
For example, a rigid rotation has
$a_B(\omega r,\omega r)=2\nu|B|\omega^2$, whereas its symmetric
strain is zero. This local observation does not introduce additional
physical dissipation: for every globally divergence-free
$u\in H^1_0(\Omega)^2$, integration by parts gives
\[
 \nu\int_\Omega|\nabla u|^2
      =2\nu\int_\Omega|D(u)|^2,
 \qquad D(u)=\tfrac12(\nabla u+\nabla u^{\mathsf T}).
\]
If $u=\omega r$ inside $B$, the right-hand side is exactly the
physical exterior strain dissipation. Thus local full-gradient
contributions must not be interpreted separately as physical heating.
A whole-domain reaction such as $\lambda$ in
\eqref{eq:rotation-reaction-identity} includes the interface balance
between the two background subdomains; it is not identified here
with exterior physical traction or a convergent torque. No multiplier
estimate is needed for the centered energy or qualitative convergence.

The result covers prescribed rotation of a disk whose geometric
interface is fixed. It does not cover translation of the disk,
rotation of a nonsymmetric body that changes the interface, an angular
velocity determined by a coupled rigid-body equation, or unrestricted
changes of the lifting function during a run. Those cases would
require additional arguments beyond the two common families
constructed here.

\section{Manufactured-solution verification}\label{sec:numerics}
We give a small numerical verification study of the specified conforming
method. It checks an implementation against an exact nonstationary
solution, following the manufactured-solution principle
\citep{salari2000}. The first five subsections concern a stationary
body; Section~\ref{sec:rotation-numerics} then verifies prescribed
rotation of the same fixed geometric interface.
The tests address bulk error, the physical interface trace, and mesh
transfer; they are not benchmarks for a conventional MAC implementation.

\subsection{An exact solution with nonzero interface shear}
Let $B$ be the disk of radius $R=0.2$ centered at $c=(1/2,1/2)$ in
$\Omega=(0,1)^2$. Write
\[
 X=x-c_1,\quad Y=y-c_2,\quad s=X^2+Y^2-R^2,\quad
 Q=x^2(1-x)^2y^2(1-y)^2,\quad s_+=\max(s,0).
\]
With $A=1000$, $\nu=0.1$, and $T=0.5$, define
\begin{equation}\label{eq:manufactured}
 \psi_0=AQ s_+^2,\qquad U=\curl\psi_0,\qquad
 u(x,t)=a(t)U(x),\qquad a(t)=1-e^{-t},\qquad p=0.
\end{equation}
The velocity is divergence free, vanishes inside $B$, and satisfies
no-slip on both $\Gamma$ and the outer square. Its initial value is zero.
It is smooth on either side of $\Gamma$ and globally $H^1$, so it has
the regularity required by Theorem~\ref{thm:rate}.

The ordinary bulk force is obtained by differentiating the exterior
polynomial, not from a discrete residual:
\begin{equation}\label{eq:manufactured-force}
 f(x,t)=e^{-t}U-\nu(1-e^{-t})\Delta U\quad(x\in F),
 \qquad f=0\quad(x\in B).
\end{equation}
For explicit evaluation, set
\[
 L=s^2\Delta Q+8s(XQ_x+YQ_y)+(16s+8R^2)Q.
\]
In $F$, $\Delta U=A(L_y,-L_x)$. For the normal
$n=(\cos\theta,\sin\theta)$ pointing out of the disk, the reaction in
\eqref{eq:traction-identity} is
\begin{equation}\label{eq:manufactured-traction}
 \lambda=\nu\partial_nu
 =8\nu A a(t)R^2Q(\sin\theta,-\cos\theta)\quad\hbox{on }\Gamma.
\end{equation}
Thus the interface shear is nonzero. The solution does not vanish in an
open collar of the interface, and its first spatial derivatives jump
across $\Gamma$. No surface delta term is added to the bulk load in
\eqref{eq:manufactured-force}; the constraint supplies the interface
reaction. Independent symbolic differentiation and integration by parts
check the forcing and the sign in \eqref{eq:manufactured-traction}.

The load is averaged exactly in time. On $[t_{n-1},t_n]$, with
$d_n=(e^{-t_{n-1}}-e^{-t_n})/\tau_n$, it is
$\bar f^n=d_nU-\nu(1-d_n)\Delta U$ in $F$.
The implementation evaluates the exponential difference using
\texttt{expm1}.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{numerics/figures/manufactured_geometry.pdf}
\caption{Left: one enrichment pattern for $M=16$; the second uses the
opposite side of the interface. Blue cells have the four additional
center degrees of freedom. The dashed circle bounds one kernel support.
The background discretization also extends through the white body.
Right: speed of the exact solution at $T=0.5$.}
\label{fig:numerical-geometry}
\end{figure}

\subsection{Discrete realization and numerical accuracy}
The implementation uses exactly the spaces of Section~\ref{sec:spaces}.
All coarse and local enrichment functions are represented in one fixed
hierarchical master basis. If $z_K$ is the center of a coarse cell, set
\[
 \mathcal R_h=\{K:\bigl||z_K-c|-R\bigr|<1.5h\},
\]
and alternate the two patches
\[
 \mathcal A_0=\{K\in\mathcal R_h:(z_K)_1<c_1+h/4\},\qquad
 \mathcal A_1=\{K\in\mathcal R_h:(z_K)_1>c_1-h/4\}.
\]
Both retain the complete coarse space. Their boundaries intersect the
regularization region; the two patterns are not nested.

For the regularizer, let
\[
 k(z)=\frac{\exp[-1/(1-z^2)]\,\mathbf1_{|z|<1}}
              {\int_{-1}^1\exp[-1/(1-r^2)]\,dr},\qquad
 \rho_\eps(x,y)=\frac{2}{\eps^2}
       k\left(\frac{\sqrt2x}{\eps}\right)
       k\left(\frac{\sqrt2y}{\eps}\right).
\]
This is a smooth even kernel supported in a square contained in the
radius-$\eps$ disk. Unless stated otherwise, $\eps=0.75h$ and the circle
has $P=\lceil2\pi R/h\rceil$ equal arclength panels, so
$\ell=2\pi R/P\le h$.

Bulk mass and viscosity matrices use four-point Gauss rules per
coordinate on the $h/2$ master cells. These rules integrate the
polynomial forms exactly, up to floating-point roundoff. The force and
error integrals respect the exact circular cut: cells are split into
exterior intervals using the circle equation, with additional breaks
at circle--cell-edge intersections. Uncut cells use order 10, and cut
intervals use order 24. The convolution integral is split at every
master-grid line before using order 16 in each coordinate; surface
moments use order 10 on each panel. Physical trace integration is
independent of the constraint residual and splits the circle into arcs
at all master-grid crossings.

The constraints are solved through an orthonormal basis for their row
space and a Schur complement. The singular-value cutoff is $10^{-12}$
relative to the largest singular value. No constraint is discarded in
any reported experiment: all matrices have full row rank, with a minimum
observed singular-value ratio of $6.47\times10^{-4}$. Changing the cutoff
to $10^{-10}$ or $10^{-14}$ at $M=16$ leaves the solution unchanged.
This observation is not a mesh-uniform multiplier stability claim.

The step right-hand side uses the cross-mesh mass pairing with the old
velocity. By orthogonality, this is equivalent to the constrained
$L^2$ projection in \eqref{eq:scheme}; it does not use nodal interpolation.
All energy diagnostics use the same physical mass matrix. The numerical
surface integrals are approximations to the exact moments assumed in
the theory. Consequently, the computations are a controlled approximate
realization, and the quadrature checks below do not replace a
quadrature-consistency theorem.

\subsection{Velocity convergence and physical slip}
Let $U_h$ be the piecewise constant reconstruction. We report
\begin{align*}
 E_0&=\frac{\norm{u_h^N-u(T)}_{L^2(\Omega)}}{\norm{u(T)}_{L^2(\Omega)}},
 &E_1&=\frac{\norm{U_h-u}_{L^2(0,T;U)}}{\norm u_{L^2(0,T;U)}},\\
 D_\Gamma&=\norm{\gamma_\Gamma U_h}_{L^2(0,T;L^2(\Gamma))}.
 \end{align*}
The volume norms include the body interior. In $E_1$, the exponential
time dependence of the exact solution is integrated analytically on
each interval; it is not replaced by its value at the right endpoint.

Table~\ref{tab:numerical-convergence} uses $N=400$ uniform time steps
and switches patch at every step. The three spatial lengths $h$, $\eps$,
and $\ell$ decrease together. Both velocity errors and physical slip
decrease. These four fixed-time-step results illustrate convergence;
they are not an asymptotic verification of the joint limit in
Theorem~\ref{thm:convergence}, nor do they establish a sharp spatial
rate. In particular, a rate faster than the half-order upper bound is
not a contradiction of Theorem~\ref{thm:rate}.

\begin{table}[tbp]
\centering
\caption{Velocity errors and physical no-slip defect, $N=400$. Errors
$E_0,E_1$ are expressed as percentages; $D_\Gamma$ is an absolute norm.}
\label{tab:numerical-convergence}
\begin{tabular}{rrrrl}\toprule
$M=1/h$ & $P$ & $100E_0$ & $100E_1$ & $D_\Gamma$\\\midrule
8 & 11 & 17.3205 & 34.6124 & $9.232\times10^{-4}$ \\
16 & 21 & 5.3117 & 10.6920 & $4.248\times10^{-4}$ \\
32 & 41 & 2.3140 & 4.1577 & $1.842\times10^{-4}$ \\
64 & 81 & 1.1353 & 2.4556 & $8.417\times10^{-5}$ \\
\bottomrule\end{tabular}

\end{table}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{numerics/figures/convergence.pdf}
\caption{The data in Table~\ref{tab:numerical-convergence}. Physical slip
is evaluated on the sharp circle, rather than inferred from the
regularized constraint residual.}
\label{fig:numerical-convergence}
\end{figure}

\subsection{Mesh switching, position sensitivity, and energy}
At $M=32$, keep $N=400$, $\eps$, and the panel partition fixed. Compare
a fixed patch with switching every 20, 5, or 1 steps. This changes only
the adaptation history. Table~\ref{tab:switching} shows that the final
relative velocity error stays between $2.31271\%$ and $2.31398\%$.
The accumulated projection losses are positive: the switches genuinely
discard resolved velocity components. The result supports robustness
for these histories; it does not assert identical errors for arbitrary
histories or replace the event-count-independent theorem.

\begin{table}[tbp]
\centering
\caption{Switching frequency at fixed $M=32$ and $N=400$. The last
column is $\sum_n\norm{(I-P^n)u^{n-1}}_0^2$.}
\label{tab:switching}
\begin{tabular}{rrrl}\toprule
Mesh changes & $100E_0$ & $100E_1$ & Projection loss\\\midrule
0 & 2.31271 & 4.15536 & $0.000\times10^{0}$ \\
20 & 2.31272 & 4.15484 & $4.093\times10^{-10}$ \\
80 & 2.31300 & 4.15548 & $1.553\times10^{-9}$ \\
400 & 2.31398 & 4.15772 & $6.106\times10^{-9}$ \\
\bottomrule\end{tabular}

\end{table}

At $M=24$, shifting the fixed disk center to
$c=(1/2+\alpha h,1/2)$ with $\alpha\in\{0,1/4,1/2,3/4\}$ gives
Table~\ref{tab:position}. The manufactured force is recomputed for each
center. The errors remain of comparable size, with no anomalous growth
in these four alignments. Moving the disk also changes the exact
solution relative to the outer walls, so this is a position-sensitivity
test, not an isolated test of matrix conditioning.

\begin{table}[tbp]
\centering
\caption{Four fixed interface positions, $M=24$, $N=400$.}
\label{tab:position}
\begin{tabular}{rrrl}\toprule
$\alpha$ (shift $\alpha h$) & $100E_0$ & $100E_1$ & $D_\Gamma$\\\midrule
0.00 & 3.1531 & 5.8654 & $2.456\times10^{-4}$ \\
0.25 & 3.1330 & 5.7860 & $2.571\times10^{-4}$ \\
0.50 & 3.0754 & 5.7588 & $2.523\times10^{-4}$ \\
0.75 & 2.9530 & 5.6123 & $2.601\times10^{-4}$ \\
\bottomrule\end{tabular}

\end{table}

Across all 26 saved experiment runs, the largest absolute residual of
\eqref{eq:energy} is $1.87\times10^{-17}$, that of the jump
decomposition \eqref{eq:lossdecomposition} is $2.17\times10^{-19}$,
and the largest assembled panel-average constraint residual is
$5.33\times10^{-17}$. These algebraic checks would not by themselves
establish consistency with the physical boundary condition.

A separate unforced test uses $M=16$, $N=200$, initial data equal to
the constrained projection of $U$ in \eqref{eq:manufactured}, and a
patch change at every step. Its kinetic energy decreases at every
step, ending at $1.81\times10^{-7}$ times its initial value. This test
has different data from the manufactured problem; no exact-solution
error is assigned to it.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{numerics/figures/switching_energy.pdf}
\caption{Left: the fixed-time-step switching experiment. Right:
kinetic energy in the separate unforced decay test.}
\label{fig:switching-energy}
\end{figure}

\subsection{Checks against quadrature and temporal contamination}
For the $M=16$, $N=200$ dynamic case, increasing the convolution,
surface, and cut-cell orders from $(16,10,24)$ to $(24,16,32)$ changes
the final velocity by $5.67\times10^{-8}$ of the exact $L^2$ norm
and $2.17\times10^{-7}$ of the exact $H^1$ seminorm. These changes
are much smaller than the discretization errors. An independently
assembled integration-by-parts identity using
\eqref{eq:manufactured-traction} also checks the body-force assembly.

To isolate time discretization, keep the $M=32$ patch fixed and use
$N=100,200,400,800$. Relative $L^2$ differences between successive
final-time solutions are $1.9766\times10^{-3}$,
$9.8702\times10^{-4}$, and $4.9319\times10^{-4}$. Their ratios,
$2.0026$ and $2.0013$, are consistent with first-order time stepping.
These are temporal self-convergence differences, not errors against
the exact semidiscrete solution. In the finest dynamic spatial case,
doubling $N$ from 400 to 800 changes $E_0$ from $1.13535\%$ to
$1.12074\%$; thus the reported error is not predominantly temporal.
That last comparison also changes the patch-switching frequency and
is not used to infer a temporal order.

The companion provides the solver, exact-solution verifier, independent
implementation checks, all 26 parameter files, final coefficient vectors,
and diagnostic histories,
and scripts that regenerate the tables and figures. The results support
the implementation and the stated qualitative trends. They do not prove
adaptive optimality, multiplier convergence, or general robustness of
other IB discretizations.\FloatBarrier

\subsection{Prescribed rotation on fixed geometry}\label{sec:rotation-numerics}
We also impose a nonzero prescribed velocity on the same circular interface.
The disk rotates with angular velocity $\omega(t)=a(t)=1-e^{-t}$ while its
geometric boundary remains fixed. Write $r(x)=(-Y,X)$ and
$\sigma=X^2+Y^2$. Define the compactly supported streamfunction lift
\begin{align*}
 \psi_g&=-\tfrac12\sigma\chi(\sigma),\qquad g=\curl\psi_g,\\
 \chi(\sigma)&=1-2772\int_0^{\eta(\sigma)}q^5(1-q)^5\,dq,\\
 \eta(\sigma)&=\min\!\left\{1,\max\!\left\{0,
 \frac{\sigma-0.35^2}{0.47^2-0.35^2}\right\}\right\}.
\end{align*}
The cutoff is $C^5$, $g=r$ for $|x-c|\le0.35$, and $g=0$ for
$|x-c|\ge0.47$. With the nonzero-shear field $U$ from
\eqref{eq:manufactured}, the exact solution and ordinary bulk force are
\begin{equation}\label{eq:rotation-manufactured}
 u(x,t)=a(t)(g+U),\qquad
 f=e^{-t}(g+U)-\nu(1-e^{-t})(\Delta g+\Delta U).
\end{equation}
Here $\Delta U$ is evaluated separately on each side of the interface, as
in \eqref{eq:manufactured-force}. In particular, $u=a(t)r$ and
$f=e^{-t}r$ inside the disk. The manufactured field is not only the
prescribed lift: its centered part $aU$ and its interfacial shear are nonzero.
At $T=0.5$, the $L^2(\Omega)$ norm of the continuous force beyond that
generated by $a g$ alone is $1.82845$.

Let $g_h=\curl I_h\psi_g$ use only the common coarse Hermite space.
For all tested meshes,
$R+\eps+\sqrt2h<0.35$; hence every coarse cell meeting a kernel
support lies in the rigid region. Polynomial reproduction gives
$g_h=r$ on those cells, and also throughout the disk. In particular,
every regularization support has the exact rigid lift.
The discrete centered unknown is
$w_h^n=u_h^n-a(t_n)g_h$. With $M_h,K_h$ denoting the mass matrix and
the matrix for $(\nabla v,\nabla z)$, and $b_v,b_{\Delta v}$ denoting
the corresponding continuous-field load vectors, its right-hand side
uses the force vector
\begin{equation}\label{eq:rotation-centered-load}
 d_n(b_U+b_g-M_hg_h)
 -\nu(1-d_n)(b_{\Delta U}+b_{\Delta g})
 -\nu a(t_n)K_hg_h.
\end{equation}
The last coefficient is the endpoint value $a(t_n)$, rather than its
interval average. Thus both the interpolation mismatch of $g_h$ and the
backward Euler lifting term are retained. The force is obtained from
\eqref{eq:rotation-manufactured}, not manufactured from the discrete
matrices. The same exact mass pairing implements transfer of the
centered unknown between the two enrichment patterns.

For this extension only, kernel subdivision contains each master-grid
cut and its reflection about the evaluation point. The resulting
symmetric nonnegative Gaussian weights are normalized to mass one in
each coordinate. This ensures affine moment reproduction without
negative correction weights. Diagnostics retain the mass defect before
normalization, the normalized mass and first-moment defects, and the
assembled discrepancy between $C_hg_h$ and the rigid boundary moments.
The archived static solver and its results are unchanged. Lift load
and norm integrals are split at the circles of radii $0.2,0.35,0.47$;
they use order 16 curved quadrature. These are still quadrature
approximations to the exact-integral method in the theory.

Table~\ref{tab:rotation-convergence} uses $M=16,32,64$, $N=400$, and
switches the enrichment pattern at every step. The definitions of
$E_0,E_1$ now use the total field in \eqref{eq:rotation-manufactured},
including the body interior. To distinguish boundary error from time
reconstruction error, we report both
\[
 D_{\Gamma,\mathrm{cont}}=
 \norm{\gamma_\Gamma U_h-a(t)r}_{L^2(0,T;L^2(\Gamma))},\qquad
 D_{\Gamma,\mathrm{node}}^2=
 \sum_n\tau_n\norm{\gamma_\Gamma u_h^n-a(t_n)r}_{L^2(\Gamma)}^2.
\]
The latter equals the time-integrated sharp trace of $w_h^n$.
The former is evaluated with analytic exponential time integrals,
including the cross term with $r$; it does not replace $a(t)$ by
$a(t_n)$. The finite-step temporal contribution remains when the mesh
is refined at fixed $N$.

\begin{table}[tbp]
\centering
\caption{Fixed-geometry prescribed rotation, $N=400$, with a mesh change
at every step. Total-field errors are percentages; both sharp-slip
norms are absolute.}
\label{tab:rotation-convergence}
\begin{tabular}{rrrrrr}\toprule
$M$ & $P$ & $100E_0$ & $100E_1$ & $D_{\Gamma,\mathrm{cont}}$ & $D_{\Gamma,\mathrm{node}}$\\\midrule
16 & 21 & 16.4591 & 43.3550 & $4.809\times10^{-4}$ & $4.133\times10^{-4}$ \\
32 & 41 & 3.0583 & 14.8177 & $2.566\times10^{-4}$ & $1.849\times10^{-4}$ \\
64 & 81 & 0.4792 & 4.0630 & $1.615\times10^{-4}$ & $8.455\times10^{-5}$ \\
\bottomrule\end{tabular}

\end{table}

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{numerics/rotation/figures/rotation_convergence.pdf}
\caption{Total-velocity errors and sharp-interface slip for prescribed
rotation. The two slip curves distinguish the continuous prescribed
motion from its endpoint reconstruction on each time interval.}
\label{fig:rotation-convergence}
\end{figure}

The coarse $M=16$ lift resolves the narrow cutoff transition poorly;
its velocity interpolation error is not suppressed in this test.
The final relative total-velocity error decreases from $16.4591\%$ to
$3.05830\%$ and $0.479175\%$. At $M=64$, the centered final relative
$L^2$ error against $a(T)U$ is $1.41233\%$. In comparison, the
continuous field $a(t)g$ alone would have a $12.4361\%$ relative
total-velocity error, independent of resolution. These diagnostics
confirm that the computation resolves a nontrivial fluid response
beyond prescribing the rigid motion.

At fixed $M=32$, the cases with $0,20,80,400$ mesh changes have final
relative $L^2$ errors between $3.0582811\%$ and $3.0582964\%$.
The centered projection losses are nonzero when the patch changes.
Increasing kernel, surface, original cut-load, and lift-load orders
from $(16,10,24,16)$ to $(24,16,32,24)$ at $M=16$ changes the final
solution by $5.61\times10^{-9}$ in relative $L^2$ and
$8.95\times10^{-9}$ in relative $H^1$.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{numerics/rotation/figures/rotation_switching_balance.pdf}
\caption{Left: switching frequency at fixed discretization parameters.
Right: absolute residuals of the centered energy identity and the
full reconstructed-velocity identity, including constraint work.
The latter work is an algebraic constraint functional, not a reported
hydrodynamic torque.}
\label{fig:rotation-switching}
\end{figure}

Across these eight runs, the largest absolute residual of the centered
energy identity is $1.94\times10^{-17}$, and that of the reconstructed
full-energy identity is $5.14\times10^{-16}$. The affine constraint
residual is at most $8.10\times10^{-15}$. Before kernel normalization,
the maximum one-dimensional mass defect is $2.06\times10^{-8}$;
after normalization the mass defect is at most $4.45\times10^{-16}$
and the first centered moment is below $10^{-18}$.
Independent checks differentiate the analytic lift,
verify its rigid and clamped regions, and reconstruct the sharp trace
from saved coefficients. This verifies a prescribed nonzero boundary
velocity on fixed geometry; it does not test interface translation or
fluid-driven rigid-body motion. As in the stationary experiment,
finite-resolution trends and quadrature sensitivity do not establish
a new asymptotic rate or a quadrature-consistency theorem.

\section{What the result does and does not imply}\label{sec:limits}
The estimates permit a completely different set of enriched coarse cells at every time step. Neither nesting in time nor a bound on the number of coarsening events is required. Surface panels and regularization widths may change at the same instants. Their influence enters through their maximal widths and through the common collar used in the proof, rather than through a sum of eventwise consistency errors.

This conclusion is conditional on a concrete structural choice, not on arbitrary interpolation: the full coarse space is retained, the method is conforming in a common physical Hilbert space, and transfer is the exact constrained $L^2$ projection. General remeshing methods need not share a dense fixed family of test functions. The error accumulation documented in dynamic-mesh analyses \citep{brenner2014,gawlik2015} is therefore not contradicted.

The half-order spatial estimate does not quantify the gain obtained by an adaptive marking rule. It is a robust upper bound in terms of the coarse grid and a collar construction. It does not establish optimality, a pointwise velocity rate, a uniform-in-time physical trace rate, pressure convergence, or convergence of the multiplier. The results do not imply that a poorly conditioned multiplier system is harmless for finite-precision computation. They show that velocity convergence can be proved without assuming an inf--sup estimate for that system.

The exact-integration qualification is essential. A marker implementation introduces an additional consistency term, for example
\[
 J_{h,\eps}^{\mathrm{quad}}v_h-J_\eps v_h,
\]
after an appropriate surface reconstruction. That term is absent from the exact-integral method and has not been estimated here. Section~\ref{sec:numerics} checks quadrature sensitivity for the reported computations, without adding a quadrature-consistency theorem. The same theoretical limitation applies to approximate projections, changing mass quadrature, solver tolerances, subcycling, and conventional coarse--fine MAC stencils. Proving bounds for these modifications is a separate extension, not a consequence of replacing their matrices by the notation in this paper.

Prescribed rotation of a fixed disk is covered by the common lifting constructed in Section~\ref{sec:fixed-geometry}. For general prescribed rigid-body motion, the interface itself moves; a collar of the entire swept interface is generally too large to be a dense approximation device. A time-dependent recovery construction and its transport estimates are therefore needed. Fluid-driven motion also requires consistent momentum and total-energy coupling, including the treatment of fictitious interior fluid. These are future research modules, not consequences asserted by the fixed-geometry theorem.

For example, the prescribed heave and pitch of a plate in \citet{zheng2024swimmers} change its geometric interface, unlike rotation of a circular disk about its center. That application therefore requires a moving-geometry analysis even before its free-surface and nonlinear-flow effects are considered. Likewise, the flexible stems in \citet{he2022canopy} require structural dynamics beyond the rigid-body scope of this series.

\section{Formal verification and reproducibility}\label{sec:lean}
The accompanying Lean project checks the algebraic projection and discrete
energy layer of the analysis. It was compiled with Lean 4.19.0
\citep{demoura2021} and Mathlib \citep{mathlib2020}
at commit \texttt{c44e0c8} (the full hash is pinned in the companion).
The project contains 26 checked theorems in three source modules. The
\texttt{Energy.lean} module proves 12 Hilbert-space identities, scalar
energy estimates, telescoping statements, and a conditional composition of
the two interface bounds. The \texttt{Projection.lean} module proves five
results using Mathlib's actual orthogonal projection onto complete
subspaces, rather than treating all projection properties as hypotheses.
Finite-dimensional spaces such as $Z^n$ are complete and fit that setting. The new \texttt{Affine.lean} module adds nine checked statements for actual affine projections, the change of lifting, the centered prescribed-rotation equation, and its energy balances.

\begin{center}
\begin{tabularx}{\linewidth}{@{}p{0.40\linewidth}X@{}}
\toprule
Mathematical step & Scope of the checked result\\
\midrule
Common functions survive transfer & Subspace inclusion implies that the actual orthogonal projection fixes the common function and preserves its test moment.\\
Backward Euler energy & The Hilbert-space polarization identity and the tested step equation imply the exact energy balance.\\
Projection loss & Orthogonality splits the full jump into a time-step increment and a projection loss.\\
Changing spaces & The exact energy identity telescopes for an arbitrary sequence of complete subspaces; nesting is not assumed.\\
Residual accumulation & A supplied one-step energy inequality yields the cumulative bound without an additional event-count factor.\\
Prescribed rotation & The exact affine projector preserves homogeneous test moments; centering the discrete equation retains the angular-acceleration and endpoint viscous terms.\\
Driven energy & Centered energy and physical kinetic-energy identities include their respective forcing or prescribed-lift work terms; the centered balance telescopes on changing spaces.\\
Interface estimate & Given the regularization and panel-approximation inequalities, the moment constraint and triangle inequality yield the physical trace bound.\\
\bottomrule
\end{tabularx}
\end{center}

The final build and the explicit \texttt{\#print axioms} checks passed.
The listed foundational axioms are only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}; there is no
\texttt{sorryAx} and no user-declared axiom. The companion contains the
pinned project manifests, source hashes, commands, and compiler logs.

This is not a Lean formalization of Theorems~\ref{thm:convergence} ,
\ref{thm:rate}, or the prescribed-rotation extension in their entirety. Zero extension, convolution and trace
estimates, fractional panel approximation, the finite element and collar
construction, solenoidal density, the evolution equation, and passage to
the strong limit are proved in the mathematical text. In particular, the
Lean theorem that composes the interface bounds does not establish its
analytic hypotheses. The verified layer checks an important part of the
argument but does not certify originality or replace review of the
remaining analysis.

The manuscript and companion were developed primarily by AI agents; the detailed disclosure at the end of this manuscript states the author's current understanding of the proofs. The
manufactured-solution computations in Section~\ref{sec:numerics} are
implementation checks and numerical illustrations, not formal proofs.
The reproducibility package contains the complete LaTeX sources,
bibliographic database, Lean sources, numerical solver, raw experiment
data, and independent implementation checks. Downloaded dependency caches
are excluded. The original 17 Lean theorems remain unchanged; nine affine identities were added for version 0.3. None of these theorems certifies the numerical implementation or the analytic construction of the common lifting.

\appendix
\section{A kernel obstruction to an unrestricted multiplier assumption}\label{app:kernel}
The following elementary calculation motivates avoiding an unproved multiplier stability hypothesis. It is a diagnostic example, not a separate claim of novelty; Fourier analysis of IB kernels and planar boundaries has an established literature \citep{hua2022}, and rigid-body mobility conditioning is discussed in \citet{kallemov2016}.

On an even periodic row with $N$ aligned markers at spacing $h$, the integer samples of the standard four-point Peskin kernel are $\phi(0)=1/2$, $\phi(\pm1)=1/4$, and zero at all other integers. The tangential convolution is therefore
\[
 (A\lambda)_j=\tfrac14\lambda_{j-1}+\tfrac12\lambda_j+\tfrac14\lambda_{j+1}.
\]
For $\lambda_j=(-1)^j$, $A\lambda=0$. A tensor-product spreading operator on a straight aligned interface consequently has a nonzero alternating force mode whose spread is zero. This is a genuine kernel of the coupling map, independent of the downstream fluid solver.

The Fourier symbol is
\[
 m(\theta)=\tfrac12+\tfrac12\cos\theta=\cos^2(\theta/2).
\]
After deleting the exact Nyquist mode, the neighboring mode still has
\[
 m(\pi-2\pi/N)=\sin^2(\pi/N)\longrightarrow0.
\]
Thus deleting the exact kernel alone does not produce a uniform $\ell^2$ inverse bound for this tangential smoothing map. This calculation does not determine the inf--sup constant of every IB formulation, every marker placement, or every Sobolev-scaled multiplier norm. Nor does a multiplier null mode prevent existence or uniqueness of the constrained velocity. It does rule out an unrestricted claim that all marker-force modes remain uniformly observable for all familiar kernel/grid configurations.

\section*{AI use, human understanding, and verification limits}
The research direction, scope, and revision requests were provided by Sida He.
OpenAI ChatGPT/Codex agents generated most of the mathematical derivations,
manuscript text, numerical implementation, and Lean formalization, and performed
automated literature searches and internal checks. This work is therefore
disclosed as primarily AI-generated text, rather than merely language editing.

At the preparation date of this version, the author reports that he does not
understand the mathematical proofs and has not independently verified them.
The intended Hexagon disclosure is \emph{Human understanding: no parts}, with
respect to the proofs. No independent human expert verification or external
peer review of the proofs is claimed. Internal reviews by additional AI agents
do not constitute independent human mathematical review.

The Lean checks described above cover selected algebraic identities and
finite-step arguments only. They do not formalize the full PDE convergence
theorems or establish their analytic hypotheses. Numerical experiments are
implementation checks and illustrations, not proofs. The original proof source,
dependency pins, numerical results, and recorded build logs are retained in the
companion reproducibility material. This preparation revision does not claim a
new Lean compilation or a new numerical experiment. The manuscript is offered
for critical scrutiny; its correctness and novelty are not certified by these
disclosures or by repository acceptance.

\paragraph{Relationship to companion manuscripts.} The other parts of this series are Part~II \citep{partii2026}, and Part~III \citep{partiii2026}. They are cited as unpublished companion manuscripts; no public identifier or acceptance is claimed. Each part has its own hypotheses and scope. The series is not asserted to be a chain of special-case theorems.

\paragraph{Availability of reproducibility material.} A separate versioned package has been prepared with the Lean source, dependency lockfiles, numerical code, and archived results. No public repository URL or archive identifier has been assigned to that package at the preparation date of this manuscript. The mathematical source submitted to Hexagon does not itself contain the Lean project.

\end{document}